\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[margin=1.02in,headheight=15pt,headsep=17pt,footskip=28pt]{geometry}
\usepackage{microtype,xcolor,fancyhdr,titlesec}
\usepackage[colorlinks=true,linkcolor=teal,urlcolor=teal,citecolor=teal,pdfauthor={Christopher D. Long}]{hyperref}
\definecolor{sea}{HTML}{006461}
\definecolor{ink}{HTML}{18334A}
\definecolor{slate}{HTML}{516579}
\titleformat{\section}{\Large\sffamily\bfseries\color{ink}}{\thesection}{0.6em}{}
\titleformat{\subsection}{\large\sffamily\bfseries\color{sea}}{\thesubsection}{0.55em}{}
\titleformat{\paragraph}[runin]{\bfseries\color{ink}}{}{0pt}{}
\titlespacing*{\section}{0pt}{2.3ex plus .5ex}{1.2ex}
\titlespacing*{\subsection}{0pt}{2.2ex plus .5ex}{1ex}
\titlespacing*{\paragraph}{0pt}{1.65ex plus .5ex}{.5em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\runninglabel}{Moment tests}
\hypersetup{pdftitle={Positive polynomial and rational approximation for Bernoulli factories}}
\renewcommand{\runninglabel}{Positive approximation}
\title{Positive polynomial and rational approximation for Bernoulli factories}
\author{Christopher D. Long}
\date{11 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We study uniform error $O(N^{-r/2})$ for probability polynomials and ratios of positive Bernstein polynomials of degree $N$. For $f\in C^{r-1,1}[0,1]$ with $\min(f,1-f)\ge c[x(1-x)]^A$, the sharp universal upper threshold on $A$ is $r(r-1)/(r-2)$ for nested polynomial decisions when $r>2$, and $r^2/(r-4)$ for rational experiments when $r>4$. Both include equality. In the rational case a count of conjugate zeros grouped by location and function value gives an exact mixture without a logarithmic loss. Degree is measured before independent repetitions. We also give explicit approximation constants, compatible sampling operators and results on scalar corrections.
\end{abstract}
\section*{Introduction}
A degree-$N$ Bernoulli experiment in this paper tosses a coin of unknown bias $x$ exactly $N$ times and makes a randomized decision using its head count. Its success probability has Bernstein coefficients in $[0,1]$. If a third outcome calls for an independent repetition, the eventual success probability becomes a ratio $A/(A+B)$ where $A$ and $B$ give the probabilities of the terminal outcomes on a single attempt. We allow independent auxiliary randomness. Degree controls the number of biased inputs per attempt. It need not bound the total expected cost after repetition.

We ask how close to zero or one a smooth target can come at an endpoint while still admitting a prescribed approximation rate. Sections 2 and 4 give sharp guarantees over classes defined by a lower bound. Above the indicated threshold some targets fail. This does not exclude easier individual targets. In the polynomial model, decisions already made must persist when the degree increases. In the rational model an initial random choice selects an experiment. A bound on the mass assigned to large degrees describes the tail of this choice.

Section 1 provides operators for the polynomial construction. Section 3 develops the root multipliers used for rational experiments. The critical case of Theorem~\ref{thm:rat-sharp} requires additional control because a uniform logarithmic bound at every small minimum would give too large a degree. Section 5 treats arbitrary continuous targets and two compatibility questions. Appendix A makes constants explicit in the Lorentz construction. Here $r$ is a positive integer except where a separate convention is given. The questions and notation are drawn from Occil's notes cited at the end.

\section{Compatible Bernstein operators}

We check Propositions B10, B10C and B10D of P.~Occil,
\emph{Approximations in Bernstein Form} (\texttt{peteroupc.github.io/bernapprox.html}). We also treat the two
Boolean sums in note 24 of \emph{Open Questions on the Bernoulli Factory
Problem} and their higher-order analogues.
Write $B_n f(x)=\mathbb E f(\operatorname{Bin}(n,x)/n)$, and let
$[P]_{N,k}$ be the normalized degree-$N$ Bernstein coefficient of $P$.
For a polynomial sequence $P_n$ of degree at most $n$ put
\[
 \mathcal D_n(P)=\max_{0\le k\le 2n}|[P_{2n}-P_n]_{2n,k}|.
\]
This controls both signs in the coefficient condition (PB). For
$f\in C^{r-1,1}[0,1]$ put $L=\operatorname{Lip}(f^{(r-1)})$ and
$M_j=\|f^{(j)}\|_\infty$ when the derivative is continuous.

\subsection{A rational extrapolation formula for every order}

Let $b_0=1$, $b_{2j}=2^{1-j}j!$ for $j\ge1$, and
$b_{2j+1}=(b_{2j}b_{2j+2})^{1/2}$. These bound scaled absolute
moments. For a single sampling step we can use $b_4=3/16$.

\begin{theorem}
For integral $r\ge1$ put $h=\max(1,r-1)$, $s=r/2$, and take $n$ divisible by
$2^{h-1}$. Define
\[
 a_i=\prod_{\substack{0\le j<h\\j\ne i}}\frac{2^j}{2^j-2^i},
 \qquad P_n=\sum_{i=0}^{h-1}a_i B_{n/2^i}f,
 \qquad A_r=\frac{b_r}{r!}\sum_{i=0}^{h-1}|a_i|\,2^{is}.
\]
Then
\[
 \|P_n-f\|_\infty\le A_r L n^{-s},\qquad
 \mathcal D_n(P)\le(1+2^{-s})A_r L n^{-s}.
\]
These bounds require only the indicated Lipschitz seminorm.
\end{theorem}

\begin{proof}
For $d\ge1$ the polynomial $B_m(t^d)(x)$ is a polynomial of degree
at most $d-1$ in $1/m$ with constant term $x^d$. Indeed, in the
expansion by the number $\ell$ of distinct indices of the $d$ draws,
its coefficient on $x^\ell$ is the number of partitions of $d$ labels
into $\ell$ blocks times $(m)_\ell/m^d$, with falling factorials.
The $a_i$ interpolate at zero in the variable $1/m$.
Thus $P_n$ reproduces every polynomial of degree at most $r-1$.

For $m\le N$ and $x=k/N$ the coefficient $[B_m f]_{N,k}$ equals
$\mathbb E f(Y)$ for $Y$ the fraction of marked objects in $m$ draws
without replacement from $N$ objects with $k$ marked. Both this
variable and the fraction from independent draws satisfy
$\mathbb P(|Y-x|>u)\le 2\exp(-2mu^2)$, by Hoeffding's inequality
and his comparison for sampling without replacement
(W.~Hoeffding, JASA \textbf{58} (1963), 13--30, Section~6).
Integration gives $\mathbb E|Y-x|^r\le b_r m^{-s}$ for even $r$
and Cauchy--Schwarz supplies the odd orders.
Subtract the Taylor polynomial of order $r-1$ at $x$, leaving a
remainder bounded by $L|Y-x|^r/r!$. For evaluation at $x$ the
Taylor contribution is $f(x)$. For the difference of degree-$2n$
coefficients the two Taylor contributions cancel exactly. Summing the
bounds for the two sample sizes gives the assertions.
\end{proof}

At $r=4$ the weights in increasing order of sample size
are $(1/3,-2,8/3)$ and $A_4=1/8$ using the sharper moment estimate.
Indeed, for $v=x(1-x)$ the fourth central moment of a binomial fraction
is $m^{-2}(3v^2+v(1-6v)/m)\le3/(16m^2)$.
For $m\ge2$ the bracket is increasing on $[0,1/4]$ and for $m=1$ its
maximum is $1/12$. Convex comparison gives the same bound without
replacement. This proves B10, even at $n=4$, and adds
$\mathcal D_n(P)\le 5L/(32n^2)$.

\paragraph{Coefficient margins.}
For $r\ge2$ let $K=\operatorname{Lip}(f')$.
Hypergeometric averaging, Taylor expansion of order one and the variance
bound $1/(4m)$ give
\[
 \max_k |[P_n]_{n,k}-f(k/n)|
 \le \frac K{8n}\sum_i |a_i|2^i.
\]
For $r=1$ the coefficients are exactly $f(k/n)$. Hence, for
$\eta\le f\le1-\eta$ with $\eta>0$, take
$\delta_n=A_r L(1+2^{-s})n^{-s}/(1-2^{-s})$.
Start when the margin bound plus $\delta_n$ is at most $\eta$.
The polynomials $P_n-\delta_n$ and $1-P_n-\delta_n$ give increasing
Bernstein lower bounds on dyadic levels for the two outcomes.
One can use zero lower bounds at earlier levels.

\paragraph{Rational samples with quadratic clustering.}
All sample arguments already belong to the $n+1$ point uniform grid.
One can further reduce the number of function evaluations. For an even
integer $N\ge\max(2r,\sqrt n)$ use the points
$u_j=2(j/N)^2$ for $0\le j\le N/2$ and $u_{N-j}=1-u_j$.
At every required argument interpolate on $r$ consecutive nearby nodes
using the interval containing the argument and enough immediate
neighbors, with a nearest node for $r=1$.
The maximum node gap is at most $2/N$. The divided-difference
remainder bound gives error at most $L(2r/N)^r/r!$.
For $C^{r-1,1}$ this follows by extending by endpoint Taylor
polynomials and smoothing, since the essential bound on the $r$th
derivative stays at most $L$. If the argument equals a node one
can simply return its value. Thus the same theorem holds with
\[
 A_r\ \text{replaced by}\quad
 A_r+\frac{(2r)^r}{r!}\sum_i|a_i|.
\]
The coefficient margin needs the extra interpolation error times
$\sum_i|a_i|$. With the least qualifying even $N$, the scheme uses
$O(r+\sqrt n)$ samples. All interpolation weights are rational.
For inexact values, divide a desired per-interpolation error by the
largest sum of absolute interpolation weights over the finite list
of arguments, then add this error times $\sum_i|a_i|$ to the
coefficient allowance.

\subsection{The Boolean sums and the derivative convention}

For an integer $h\ge1$ let $U_{n,h}=I-(I-B_n)^h$ so that
$U_{n,2}=B_n(2I-B_n)$ and $U_{n,3}=B_n(3I-3B_n+B_n^2)$.
Write $P_n=U_{n,h}f$. Use the original $b_r$ defined above,
without the one-step improvement.
\begin{theorem}
For integral $1\le r\le 2h$ and $s=r/2$, set
\[
 F=\frac12\sum_{j=2}^{r-1}\frac{2^j M_j}{j!}\,[j(j-1)]^h,\qquad
 G=\frac{b_r L}{r!}\sum_{\ell=1}^h \binom h\ell\ell^s .
\]
For all $n\ge1$,
\[
 \|P_n-f\|_\infty\le F n^{-h}+G n^{-s},\qquad
 \mathcal D_n(P)\le(1+2^{-h})F n^{-h}+(1+2^{-s})G n^{-s}.
\]
In particular this gives (PB) for $h=2$, $r=3,4$, and $h=3$, $r=5,6$,
when $M$ controls the derivatives through order $r$.
\end{theorem}
\begin{proof}
In the monomial coefficient $\ell^1$ norm on degree at most $j$,
$I-B_m$ has operator norm at most $j(j-1)/m$.
Indeed, $B_m(t^a)$ is the probability generating function of the number
of distinct indices among $a$ independent draws from $m$ indices.
Its distance from $t^a$ is twice the collision probability, bounded by
$a(a-1)/m$. In particular $I-B_m$ kills affine functions.
Each $(t-x)^j$ has coefficient norm at most $2^j$.
Evaluation on $[0,1]$ or taking a Bernstein coefficient in any valid
degree applies weights in $[0,1]$ to the monomial coefficients, since
$[t^a]_{N,k}=(k)_a/(N)_a$. When the polynomial vanishes at $1$ either
operation is bounded by half its coefficient norm.
Apply these estimates to $(I-B_n)^h$ for approximation, and to
$(I-B_n)^h-(I-B_{2n})^h$ for the elevation difference, acting on the
Taylor polynomial at the evaluation point or fine type $x=k/(2n)$.
In the latter case the difference has degree at most $2n$ even if
$r-1>2n$. This gives the terms with $F$.

For the Taylor remainder expand $U_{m,h}$ in powers $B_m^\ell$.
Evaluation of $B_m^\ell$ at $x$ uses $\ell$ successive binomial
fractions, each with parameter the preceding fraction. Its elevated
coefficient uses a hypergeometric first fraction followed by $\ell-1$
binomial fractions. Each centered increment has conditional moment
generating function at most $\exp(t^2/(8m))$ by the same comparison
and Hoeffding's lemma. Multiplication of the conditional bounds gives
tail $2\exp(-2mu^2/\ell)$ about $x$. The remainder expectation in
absolute value is therefore at most $b_r L(\ell/m)^s/r!$.
Summation gives the terms with $G$.
\end{proof}

The displayed definition of $M$ in Occil's conjecture has an unused
index. If only $\|f^{(r)}\|_\infty$ is allowed, a uniform constant
independent of the target and its approximation constant $D$ fails
even for these Boolean sums when $3\le r\le2h$.
Take $f_\varepsilon(x)=1/4+x^2/4+\varepsilon x^r$ for
$0<\varepsilon<1/4$. Each has the stipulated approximation order
with some finite $D$. But $U_{n,h}(x^2)=x^2+n^{-h}x(1-x)$, so the
central coefficient of $P_{2n}-P_n$ tends at fixed $n$ to
\[
 -\frac{1-2^{-h}}{4n^h}\frac{n}{2(2n-1)}<0,
 \qquad \|f_\varepsilon^{(r)}\|_\infty=r!\varepsilon\longrightarrow0.
\]
The extrapolation formula above avoids this ambiguity.

\subsection{A direct check of B10C and B10D}

Let $H_j$ bound the H\"older seminorm of $f^{(j)}$ of exponent
$0<\alpha\le1$. For $n\ge2$, twice differentiating the Bernstein
expansion and integrating the second differences gives
\[
 (B_n f)''(x)=(1-1/n)\mathbb E f''(Z),\qquad
 Z=\frac{\operatorname{Bin}(n-2,x)+U+V}{n},
\]
where $U,V$ are independent uniform variables on $[0,1]$, independent
of the binomial variable. The mean displacement is $(1-2x)/n$ and
\[
 \mathbb E(Z-x)^2=\frac{(n-6)x(1-x)+7/6}{n^2}.
\]
This is at most $1/(2n)$ for $n\ge3$ and $1/(4n)$ for $n\ge6$.
Since $\|(I-B_n)g\|_\infty\le\|g''\|_\infty/(8n)$, applying this
to $g=(I-B_n)f$ and using the H\"older condition directly gives
\[
 \|f-U_{n,2}f\|_\infty
 \le \frac{M_2}{8n^2}+\frac{H_2}{8n(2n)^{\alpha/2}}
 \qquad(n\ge3).
\]
Using the first order Taylor polynomial of $f''$ instead gives
\[
 \|f-U_{n,2}f\|_\infty
 \le \frac{M_2+M_3}{8n^2}
      +\frac{H_3}{8n(1+\alpha)(4n)^{(1+\alpha)/2}}
 \qquad(n\ge6).
\]
Both are stronger than the corresponding proposed estimates.

\paragraph{Two checks on the table in Occil's approximation notes.}
The $C^3$ row of the approximation table asserts a uniform $O(n^{-2})$
error for $2B_n-B_{n/2}$. Take $f(x)=1/4+|x-1/2|^{7/2}$.
At $x=1/2$ its signed approximation error multiplied by $n^{7/4}$
tends to $(2-2^{7/4})\mathbb E|Z_0/2|^{7/2}\ne0$ for a standard
normal $Z_0$, by the central limit theorem and the fourth moment bound.
This concerns the table's uniform claim only. The extrapolation
theorem supplies $O(n^{-3/2})$ for all $C^3$ targets.

Also, step 2 following the table does not ensure coefficient positivity.
For $f(x)=1/48+(x-1/2)^2$ and $\epsilon=1/48$, the row for $U_{n,2}$
with Lipschitz second derivative takes $M_2=2$, $L_2=0$ and gives
$n=\lceil 12^{2/3}\rceil=6$. But its central coefficient is
$2f(1/2)-B_6 f(1/2)=1/48-1/24<0$. The coefficient estimates above
are one way to certify a valid starting degree.
\section{Endpoint zeros and constraints on positive approximation}

Here the degree of a truncated series is the largest degree of its
retained components, counting both numerator and denominator for a
quotient. A separate convention would measure the number of terms only.
An approximation rate in that convention gives no control on degrees.

\subsection{An obstruction at a succession of small local minima}

\begin{theorem}
For every integer $r>2$ there is $f\in C^{r-1,1}[0,1]$ with
$c x^A\le f(x)\le 1/2$ for some $c>0$ and integer $A$, for which
no polynomials of degree $n$ with nonnegative Bernstein coefficients
at degree $n$ give uniform error $O(n^{-r/2})$, even along the dyadic
degrees. For every integer $r>4$ the analogous assertion holds even for
nonnegative sums of ratios of two such polynomials of degrees at most
$n$, with positive denominators on the open interval.
\end{theorem}

\begin{proof}
Write $x(z)=e^z/(1+e^z)$. For a polynomial $P$ of the indicated kind,
$S(z)=(1+e^z)^nP(x(z))$ is a sum of nonnegative multiples of $e^{kz}$.
Thus $S_1^2\le S_0S_2$ at $z_i=z_0+ih$. The second derivative of
$\log(1+e^z)$ is $x(z)(1-x(z))$. Consequently
\[
 P_1^2\le P_0P_2\exp(n h^2 x(z_2)).
\]
For a quotient $R=P/Q$, elevate both polynomials to $n$.
The second derivative of $\log((1+e^z)^n Q(x(z)))$ is a variance on
$[0,n]$, at most $n^2/4$. Hence $R_1^2\le R_0R_2\exp(n^2h^2/4)$.
Cauchy--Schwarz preserves either three-point bound under nonnegative
summation.

Let $u_j=2^{-j}$ for $j\ge 2$, and take
$\phi(v)=v^2(1-16v^2)_+^r$. Put
\[
 f(x)=c\left(x^A+\sum_{j\ge2}u_j^r\phi((x-u_j)/u_j)\right).
\]
The supports are disjoint. Derivatives of orders $i<r$ of each bump
are $O(u_j^{r-i})$, and their derivatives of order $r-1$ have uniformly
bounded Lipschitz constants. These estimates extend through zero.
Choose $c>0$ small enough for the asserted range.

Take $n=u_j^{-b}$, with $b$ a positive integer, and $x(z_0)=u_j$.
For polynomials use $h=(nu_j)^{-1/2}$ and $b>2(r-1)/(r-2)$.
The factor in the three-point bound stays bounded because $x(z_2)\le e^{2h}u_j$. The two increases
$x(z_i)-u_j$, $i=1,2$, are comparable to $u_j h$. Thus for
$A>r-1+b$,
\[
 f_0=o(f_1),\qquad f_1\asymp f_2\asymp u_j^{r-1}/n,
 \qquad n^{-r/2}=o(f_1).
\]
This contradicts the three-point bound for any putative approximants.
For quotients take $h=1/n$, $b>2r/(r-4)$ and $A>r+2b$.
Now $f_1\asymp f_2\asymp u_j^r/n^2$, with the same contradiction.
The exponential coordinates serve only in the impossibility proof.
\end{proof}

The polynomial obstruction applies to the probability of a decision by
time $n$ in any factory, including a factory with independent fair bits.
It also applies to nested lower polynomials starting with nonnegative
coefficients. A signed initial lower polynomial satisfies a weaker
algebraic requirement. In that interpretation an additive downward shift
of compatible signed approximants suffices. Multiplying a Bernstein
polynomial by $x+(1-x)$ preserves nonnegativity under elevation.

\subsection{A positive result including all endpoints at orders one and two}

The next construction handles $r=1,2$ under polynomial lower bounds alone. At higher orders it covers in particular every
analytic target meeting the interior range condition. Its envelopes have
constant total undecided probability at a given level, so they also
give a series with rational polynomial components.

\begin{theorem}\label{thm:edge}
Let $r\ge1$ be integral, $p=r/2$, and let $f\in C^{r-1,1}[0,1]$
take values in $[0,1]$ and strictly interior values on $(0,1)$.
At either endpoint where $F=f$ or $F=1-f$ vanishes write $t$ for
distance to that endpoint. Assume one of the following.
\begin{enumerate}
\item The first nonzero Taylor term is $c t^d$ with $1\le d<r$,
$c>0$.
\item Near the endpoint $F(t)\ge c t^A$ for some $c>0$, $A\ge r$,
and $F^{1/r}$ is Lipschitz there.
\end{enumerate}
Then there are rational Bernstein coefficient arrays for simultaneous
acceptance and rejection, nonnegative and increasing under dyadic
elevation, with sum $1-\delta_n$ at every type, where $\delta_n$
is rational and $O(n^{-p})$. Their Bernstein averages converge uniformly
to $f$ and $1-f$, respectively. With supplied quantitative bounds and
effective evaluations of the function at rational points, the construction
uses rational arithmetic. In particular it applies at $r=1,2$ under
the polynomial lower bounds alone.
\end{theorem}

\begin{proof}
We detail the construction since clipping the signed approximants
independently need not preserve the elevation inequalities.
By reflection it suffices to describe the left endpoint.
Call a zero with a leading term of order $d\le p$ a low-order zero.
All other zeros will be called flat for this proof. At a flat zero of
the first kind in the statement put $A=d$, and at a zero of the second
kind put $d=r$. In either case
\[
 d>p,\qquad F^{1/d}\ \text{is Lipschitz},\quad F(t)\ge c t^A,
 \qquad \gamma=1-2p/d+p/A>0.                       \tag{E1}
\]
For a leading Taylor term the root estimate follows by differentiating
on the open interval and using $F'(t)=O(t^{d-1})$. For $r=2$ and
$F'(0)=0$ the root estimate is automatic. Indeed let $L>0$ bound
the Lipschitz constant of $F'$. A step $-F'(t)/L$ stays in $[0,2t]$.
Nonnegativity and Taylor's inequality imply $|F'(t)|^2\le 2LF(t)$.
At $r=1$ the root estimate is the initial hypothesis.
The constant $c$ in (E1) can be decreased from the Taylor coefficient.

\paragraph{A fixed allocation of the error.}
Choose a rational polynomial $w^f$ with Bernstein coefficients $1/2$
except at low-order zeros. At a low-order zero of $f$ set the first
$d$ coefficients from that end to zero, and at one of $1-f$ set them
to one. Take degree $2r+2$ so the prescriptions do not overlap.
Set $w^{1-f}=1-w^f$. Write $w^F_{n,k}$ for elevated coefficients.
At a low-order zero of $F$, they vanish for $k<d$ and are comparable
to $t^d$ for $k\ge d$ with $t=k/n$ near zero. Indeed their value lies
between half the probability of exactly $d$ successes and the probability
of at least $d$ successes in sampling $2r+2$ places without replacement
out of $n$ with $k$ successes. The lower bound holds because the
coefficient at $d$ is $1/2$. At a flat zero both weights tend uniformly
to $1/2$ as $t\to0$. Elsewhere a weight is bounded below away from its
own low-order zeros. Elevation preserves these weights exactly.

\paragraph{Signed centers and local bounds.}
Use the extrapolation formula $P_n=\sum_{i=0}^{h-1}a_i B_{n/2^i}F$,
$h=\max(1,r-1)$,
$a_i=\prod_{0\le j<h,\ j\ne i}2^j/(2^j-2^i)$.
It reproduces degree $r-1$ by interpolation in inverse sample size.
At $t=k/n$ take its degree-$n$ coefficient, namely
$\sum_i a_i\mathbb E F(Y_i)$, where $Y_i$ is the fraction in a
sample of $m_i=n/2^i$ from $n$ bits with $k$ ones.
Approximate the coefficient for $f$ within $n^{-r}$ by a rational
number and use its exact complement for $1-f$. At a low-order zero
set the center for $F$ equal to zero for $k<d$ and the opposite
center to one. Denote the results by $q^F_{n,k}$. If $E$ denotes
elevation from $n$ to $2n$, then, for a finite constant $C$,
\[
 |(E q^F_n)_k-q^F_{2n,k}|\le C n^{-p} w^F_{2n,k}.     \tag{E2}
\]
Here and below constants can depend on the target and its quantitative
bounds.

Indeed for a sample of size $m$ from $N$ bits with $k$ ones and
$t=k/N$, the count $mY$ also counts successes in $k$ draws from
$m$ ones and $N-m$ zeros. Hoeffding's bound gives
$\mathbb E|Y-t|^j\le b_j k^{j/2}/m^j$ for $j\ge1$,
where $b_j=2j!$ suffices by integration.
At $N=2n$, use the Taylor polynomial at $t=k/(2n)$ through degree
$r-1$. Its parent and child contributions agree exactly. The errors
before rounding are thus bounded in sum by
\[
 (2^p+2^{-p})\frac{b_r L}{r!}\sum_i |a_i| 2^{ir}(t/n)^p,
 \qquad L=\operatorname{Lip}(F^{(r-1)}).
\]
At a low-order zero the correction in the first $d$ positions costs
at most $\frac{L}{r!}\sum_i |a_i|(2^i d/n)^r+n^{-r}$,
by comparison with the Taylor polynomial at zero, whose coefficients
there vanish, and $Y_i\le 2^i d/n$ there.
For $k<d$ the corrected elevation error is zero, and for $k\ge d$
both $n^{-r}$ and $(t/n)^p$ are $O(n^{-p}t^d)$ when $d\le p$.
Reflection gives the other endpoint estimate. This proves (E2).

At a low-order zero, for $k\ge d$ and $t$ sufficiently small,
$q^F_{n,k}\ge c' t^d$ for large $n$. Indeed the leading term contributes
$c(k)_d/(n)_d\ge c(d!/d^d)t^d$ and all remaining terms contribute
$O(t^{d+1})$, using $Y_i\le 2^i t$ and $t\ge1/n$.
Away from zeros the centers converge uniformly to $F(t)$ by the
same moment estimate with $j=1$.

Choose rational $\delta_n\asymp K n^{-p}$ with
$0<\rho\le\delta_{2n}/\delta_n\le3/4$.
For example, at $n=2^j$ take
$K\,2^{-r\lfloor j/2\rfloor}(3/4)^{j\bmod 2}$, with $K$ a positive integer.
At a flat endpoint, uniformly as $n$ grows,
\[
 q^F_{n,k}=F(t)+o(F(t)+\delta_n).                      \tag{E3}
\]
To verify this put $H=(F(t)+\delta_n)^{1/d}$.
For small $t$, all $Y_i\le2^i t$ lie in the root-estimate
neighborhood. If $J$ is the Lipschitz constant of $F^{1/d}$, then
\[
 \frac{|q^F_{n,k}-F(t)|}{H^d}
 \le \frac{n^{-r}}{H^d}
 +\sum_i |a_i|\sum_{j=1}^d \binom{d}{j} J^j b_j 2^{ij}
       \left(\frac{t}{nH^2}\right)^{j/2}.
\]
This follows by bounding the change in the $d$th power by
$(H+J|Y_i-t|)^d-H^d$ and applying the moment estimate.
Since $t\le c^{-1/A} H^{d/A}$,
$t/(nH^2)\le c^{-1/A} n^{-1}\delta_n^{1/A-2/d}=O(n^{-\gamma})$.
On compact regions with $F>0$ ordinary uniform consistency suffices.
This proves (E3).

\paragraph{Clipping.}
Choose $\theta=1/8$ and $0<\alpha<\theta\rho/8$.
Use $K$ large enough in (E2) that its right side is at most
$(\alpha/8)\delta_n w^F_{2n,k}$.
Start at a sufficiently large dyadic level, with zero decisions on
earlier levels. At each new level $n$ let $l^F$ be the elevated
previous decisions (zero initially). Set
\[
 a^f=\max\{l^f,\min(q^f-\delta_n w^f,1-\delta_n-l^{1-f})\},
 \qquad a^{1-f}=1-\delta_n-a^f .
\]
The interval is nonempty since the previous gap was larger.
By symmetry each $a^F$ satisfies, coordinatewise,
\[
 l^F\le a^F\le\max\{l^F,(q^F-\delta_n w^F)_+\}.        \tag{E4}
\]
Call a coordinate small for $F$ if it lies in a fixed small neighborhood
of a flat zero of $F$ and $F(t)<\theta\delta_n$. We prove
\[
 \begin{array}{ll}
 a^F_{n,k}\le F(t)/4 &\text{at small coordinates},\\
 a^F_{n,k}\le q^F_{n,k}-\alpha\delta_n w^F_{n,k}
       &\text{at all other coordinates}.
 \end{array}                                                 \tag{E5}
\]

\paragraph{Separation of small and large values.}
For $m\le n$ let $Y$ be the fraction in a sample of size $m$ without
replacement from $n$ bits having fraction $t$ of ones.
For fixed $0<a<b$, if $t$ is in a flat neighborhood and
$F(t)\le a\delta_m$, then
\[
 \Pr\{F(Y)\ge b\delta_m\}\le C m^B t^B\exp(-c_1 m^\eta),
 \quad B=\lceil A\rceil,
 \quad \eta=\min(\gamma,1-p/d)>0,                         \tag{E6}
\]
where values of $Y$ outside that neighborhood may be included in
the event. Indeed $t\le C\delta_m^{1/A}$ and the event requires
$|Y-t|\ge c_2\delta_m^{1/d}=s$ by (E1).
The event requires at least $B$ successes for large $m$ since
$Y<B/m$ implies $F(Y)\le C(B/m)^d=o(\delta_m)$.
Union over at most $m^B$ choices of marked successes, whose joint
probability is at most $t^B$. Conditional on these, the remaining
sample fraction has population mean at most $t$ and the changes of
mean and of sample fraction cost $O(B/m)=o(s)$, taking $n\ge m\ge2B$.
The Bernstein concentration bound for sampling without replacement
gives $2\exp(-c m s^2/(t+s))$. This bound follows also by comparing
the moment generating function with that of independent draws via
the elementary symmetric mean inequality, then using the binomial
Chernoff bound. This proves (E6).
In the reverse direction, when $F(t)\ge b\delta_m$ and $Y$ is in
the flat neighborhood with $F(Y)\le a\delta_m$, the probability is
$O(\exp(-c_3 m^\eta))$. For $t\le2C\delta_m^{1/A}$ the same
separation proof without marking successes works. For larger $t$
one needs $Y\le t/2$, with probability at most $\exp(-mt/8)$.
For the right endpoint apply these statements to failures.

At a small coordinate telescope (E4) backwards, replacing maxima
by sums and using transitivity of elevation. Each earlier level $m$
contributes at most the probability that $q^F_m-\delta_m w^F_m>0$,
times a uniform bound on the centers. Near the flat endpoint this
requires $F(Y)\ge\delta_m/4$ by (E3) and the limiting weight $1/2$.
As $F(t)<\theta\delta_n\le\theta\delta_m$, (E6) bounds the total
by $C t^B\sum_{m\ge n_0}m^B\exp(-c_1m^\eta)$.
Take $n_0$ large enough for this to be at most $F(t)/4$.

At a nonsmall coordinate the proposed upper bound in (E5) is
nonnegative by (E3), the low-order estimate and uniform consistency.
It therefore holds at initialization. To propagate it to degree $2n$,
all nonsmall parents have $q^F_n-a^F_n\ge\alpha\delta_n w^F_n$.
At small parents with $F(Y)\ge 2\alpha\delta_n$ this same inequality
holds by (E3) and the first line of (E5), taking $n_0$ large.
At the remaining parents a loss of at most $C\delta_n$ is possible,
but their probability is exponentially small in a power of $n$ by
the reverse estimate with $a=2\alpha$, $b=\theta\rho$.
If the child is outside the relevant flat neighborhood, the same
estimate holds by separation in distance. Every nonzero child weight
is bounded below by a constant times $n^{-r}$, by the low-order
weight bounds. At a zero child weight no exceptional parent is
possible, since the parent then lies in the forced positions.
Consequently
\[
 (E a^F_n)_k\le (E q^F_n)_k-(7\alpha/8)\delta_n w^F_{2n,k}
 \le q^F_{2n,k}-(3\alpha/4)\delta_n w^F_{2n,k}.
\]
Use $\delta_{2n}\le3\delta_n/4$ and (E4) to conclude (E5).

Both decisions are nonnegative and their sum is $1-\delta_n$.
The two bounds (E5) and uniform consistency give uniform convergence
of the arrays to their target grid values. Ordinary Bernstein
approximation gives convergence of the polynomials. Monotone elevation
then gives one-sided approximation at every level with error at most
$\delta_n$. The increments divided by the decrease in gap are rational
Bernstein polynomials with coefficients in $[0,1]$, and their mixture
weights telescope to one. Truncating and assigning the remaining mass
to zero gives a rational polynomial approximation within the remaining
gap. Constants zero and one can of course be implemented immediately.
\end{proof}

\paragraph{Effective starting level.}
Here are details for extracting a conservative starting degree without
optimizing over unknown function values. Assume rational bounds on the
Lipschitz constants, the endpoint orders, leading coefficients and
remainder bounds, and the radii and constants in (E1). The exponent $A$
can always be rounded up in the second case. On closed intervals away
from the zeros a positive lower bound is found by taking successively
finer rational grids with errors bounded by $\operatorname{Lip}(F)$
times mesh plus evaluation error. The following choices suffice.
\begin{enumerate}
\item Put $D=2r+2$, $c_w=4^{-D}/(2r^r)$,
$V=\sum_i|a_i|2^{ir}$ and $U=1+\sum_i|a_i|$.
On $t\le1/2$ at $n\ge4D$,
$c_w t^d\le w^F_{n,k}\le \binom{D}{d} t^d$ for $k\ge d$,
taking $d=0$ here if there is no low-order zero at this end.
For the lower bound, prescribe exactly $d$ successes, using
$(k)_d\ge (d!/d^d) k^d$ when $d>0$, and
$(n-k)_{D-d}\ge(n/4)^{D-d}$. The upper bound is a union bound.
Thus one may use in (E2)
\[
 C=c_w^{-1}\left[(2^p+2^{-p})b_r LV/r!
            +2^{p+1}(1+Lr^r V/r!)\right].
\]
Take $K\ge8C/\alpha$ in the displayed dyadic choice.
\item At a low-order zero with $|F(t)-ct^d|\le R t^{d+1}$
restrict to a radius where all $2^i t$ remain in that estimate and
$(RV+1)t\le c d!/(2d^d)$. Require
$\alpha\delta_n\binom{D}{d}\le c d!/(2d^d)$.
At a flat zero shrink the radius to at most $1/(4D)$, ensuring
$w^F_{n,k}\ge3/8$ by the probability of no successes, and require
the upper bound in (E3) for $|q-F|/(F+\delta_n)$ to be at most
$\alpha/16$. On the remaining compact set it suffices to bound
$\operatorname{Lip}(F)b_1 V n^{-1/2}+n^{-r}
+\alpha\delta_n$ by the certified minimum, omitting forced
coordinates whose centers already have the prescribed values.
\item For each use of (E6) or its reverse put
$T=(aK2^p/c)^{1/A}$, $S=(b^{1/d}-a^{1/d})K^{1/d}/J$ using a
positive upper bound $J$ in (E3). Put
\[
 u=\min\{S^2/[16(2T+S)],T/4\}.
\]
Require $m\ge2B$, $6B/m\le S m^{-p/d}$,
$(J B/m)^d<b K m^{-p}$ and
$2T m^{-p/A}+S m^{-p/d}$ below the flat radius.
The conditional deviation is then at least $S m^{-p/d}/2$,
and the exponential estimates can use $2\exp(-u m^\eta)$
in both directions, with the forward factor $m^B t^B$.
For every forward bound require
$2U\sum_{m\ge n_0}m^B\exp(-u m^\eta)\le c/4$.
For each reverse bound require
$8\exp(-u n^\eta)\le (\alpha/8)c_w(2n)^{-r}$,
allowing two ends and a loss $2\delta_n$ per exceptional coordinate.
\end{enumerate}
All these tests can use rational bounds. For example, replace
$\exp(-u m^\eta)$ by $s!u^{-s}m^{-s\eta}$ with integer
$s\eta>B+r+2$, and bound the resulting series by an integral
starting at $n_0-1$. Use $K n^{-p}\le\delta_n\le K2^p n^{-p}$.
Increase the starting dyadic degree until these decreasing bounds
hold, $\delta_n<1$, $n\ge4D$, the sample sizes are integral, and
the forced positions lie in their chosen neighborhoods.
\subsection{The sharp polynomial lower bound at a flat endpoint}

\begin{theorem}\label{thm:sharp-edge}
Fix an integer $r>2$ and suppose $f\in C^{r-1,1}[0,1]$ is strictly
between zero and one in the interior. If
\[
 \min(f(x),1-f(x))\ge c[x(1-x)]^A,\qquad
 0<A\le A_*:=\frac{r(r-1)}{r-2},\qquad c>0,
\]
the polynomial conclusions of Theorem~\ref{thm:edge} hold.
For each $A>A_*$ there is a counterexample even to two-sided
approximation at the required rate by polynomials with nonnegative
Bernstein coefficients at the designated degree.
\end{theorem}

\begin{proof}
For the negative part use the bump construction with
$2(r-1)/(r-2)<b<A-r+1$ rational. Restrict the indices $j$ to
multiples of its denominator so that $u_j^{-b}$ remains dyadic.
The base function $x^A$ still has the required regularity.

For the positive part retain the construction and notation of
Theorem~\ref{thm:edge}, replacing $A$ by $A_*$ if necessary.
The only additional case is a zero at which every derivative through
$r-1$ vanishes. By reflection take the zero at $0$ and write $F$
for the vanishing side. For small $t$ there is a constant $C$ with
\[
 |F''(t)|\le C t^{r-2},\quad F(t)\le Ct^r,\quad
 |F'(t)|\le C\sqrt{F(t)t^{r-2}} .
\]
For the last bound use Taylor's inequality on $[0,2t]$ for small
$t$ with second derivative bound $C_1t^{r-2}$, and step
$-F'(t)/(C_1t^{r-2})$. The step lies in $[-t,t]$ after increasing
$C_1$ by the bound $|F'(t)|\le C_2t^{r-1}$. Only small $t$ will be
used in this last estimate. The first two bounds hold on all of
$[0,1]$ with an enlarged constant.

Let $Y$ be a fraction sampled without replacement, of sample size
$m$ from any population with fraction $t$ near zero satisfying $mt\ge c_0>0$.
For each fixed $q\ge1$ the Bernstein tail estimate gives
$\|Y-t\|_q\le C_{q,c_0}\sqrt{t/m}$, by integration of the two
tails $2\exp[-m\min(v^2/t,v)/4]$. Taylor's bound on the segment
from $t$ to $Y$ therefore gives
\[
 \|F(Y)-F(t)\|_q
 \le C_q\left(\sqrt{F(t)t^{r-1}/m}+t^{r-1}/m\right).
\]
Indeed the remainder is bounded by a constant times
$t^{r-2}|Y-t|^2+|Y-t|^r$, and $(t/m)^{r/2}\le
C_{c_0}t^{r-1}/m$. Put $p=r/2$, $\beta=1-1/p>0$, and
$s=F(t)/\delta_m$. Since $t^{r-1}\le C F(t)^\beta$ by the exact
exponent $A_*$, we have
\[
 \frac{\|F(Y)-F(t)\|_q}{\delta_m}
 \le C_q K^{-1/(2p)}\big(s^{(1+\beta)/2}+s^\beta\big)
 \quad(K\ge1).                                             \tag{E7}
\]
This estimate also holds with sample size $m/2^i$ and the same
$\delta_m$ for bounded $i$, adjusting the constants. All constants
here are independent of $K$ and $m$.

Here is how (E7) replaces (E3) and (E6) in the clipping proof.
At a nonzero grid point $t=k/m$, apply (E7) to the several samples
defining the center, with $q=1$ and $c_0$ decreased to $2^{1-h}$.
At zero the unrounded center is exact. Thus by taking $K$ large,
$|q^F_{m,k}-F(t)|\le(\alpha/16)(F(t)+\delta_m)$
throughout a sufficiently small fixed neighborhood, as required in
(E5). The reverse exceptional probability at a nonsmall child there
is arbitrarily small by (E7) with $s\ge\theta\rho$,
$2\alpha<\theta\rho/2$ and $mt\ge1/2$. This suffices because
the corresponding weight is at least $3/8$. Outside the neighborhood
the exceptional event is exponentially unlikely as before.

For the first line of (E5), take a small child at level $n$, and
telescope (E4) as before. At an earlier level $m\le n$ let $Y$ be
the sampled fraction. Within the neighborhood,
$(q^F_m-\delta_m w^F_m)_+\le 2F(Y)\mathbf 1_{F(Y)\ge\delta_m/4}$.
The contribution outside it is at most $C m^B t^B e^{-c_1m}$
for $B=\lceil A_*\rceil$, by marking $B$ successes as in (E6),
since a fixed positive displacement is required. If $mt<1$ then
even the event $F(Y)\ge\delta_m/4$ requires $Y\ge c_2m^{-1/2}$
by the bound $F(Y)\le CY^r$. Marking $B$ successes and using
the Bernstein tail as in (E6) costs at most
$C m^B t^B e^{-c_3\sqrt m}$ in this case.
All these terms sum to arbitrarily little times $F(t)$ for large
starting degree.

For $mt\ge1$, we have $s\le\theta=1/8$. On
$F(Y)\ge\delta_m/4$ the difference $F(Y)-F(t)$ is at least
$\delta_m/8$ and at least $F(Y)/2$. Hence (E7) gives, for an
integer $q>1/\beta$,
\[
 \mathbb E[F(Y)\mathbf 1_{F(Y)\ge\delta_m/4}]
 \le C_q K^{-q/(2p)} F(t) s^{q\beta-1}.
\]
The dyadic sum of $s^{q\beta-1}$ is uniformly bounded because
$s\le\theta(3/4)^{\log_2(n/m)}$. Increasing $K$ makes the total small enough for (E5). At $t=0$ the sample is identically zero, so the small-coordinate estimate holds directly. For an effective version choose an integer $q>1/\beta$ in (E7). An explicit moment bound follows by integrating $2q v^{q-1}(\exp(-mv^2/(4t))+\exp(-mv/4))$ over $v\ge0$, and likewise at orders $2q,rq$. These constants can be bounded above rationally. The reverse estimate uses Markov's inequality and $s-2\alpha\ge s/2$ for $s\ge\theta\rho$, while the forward geometric sum is bounded by $\theta^{q\beta-1}/(1-(3/4)^{q\beta-1})$. Choose $K$ first and then the starting level.
All remaining steps of the proof of Theorem~\ref{thm:edge} apply.
\end{proof}
\section{Positive rational approximation through order four}

Here a rational approximant is written $A/(A+B)$, with $A,B$ having
nonnegative degree-$N$ Bernstein coefficients. A common rescaling
makes the coefficients of $A,B,A+B$ all lie in $[0,1]$. This is a
fixed rational function and can be simulated by independent repetitions
of a degree-$N$ experiment until one of the two outcomes is selected.
No bound on the number of repetitions is implicit.

\begin{theorem}\label{thm:rat}
For $r\in\{3,4\}$ let $0\le f\le1$ on $[0,1]$ and
$f\in C^{r-1,1}$. Take a rational $M\ge1$ bounding the sup norms of
its derivatives through order $r-1$ and the Lipschitz constant of the
last one. Put $B_0=2^{30}M$. For integers $m$ with
$\epsilon=1024 B_0 m^{-r}\le1/8$, there is a rational approximant of
the above type with rational coefficients, positive denominator
throughout $[0,1]$, degree $N\le140000m^2$, and uniform error less
than $4\epsilon$. Thus error $O(N^{-r/2})$ is always possible in this
model. No condition on the zeros of $f$ or $1-f$ is required.
\end{theorem}

\begin{proof}
We first prove existence using an analytic smoothing argument. At the
end we give a terminating search using only rational operations and
rational-point evaluations. The search requires no evaluation of the
analytic functions in the proof.

\paragraph{A polynomial with controlled fourth derivative.}
Extend $f$ by the two endpoint Taylor polynomials of degree $r-1$
on $[-1,0]$ and $[1,2]$, multiplied respectively by $\psi(t+1)$ and
$\psi(2-t)$, where $\psi(y)=140\int_0^y v^3(1-v)^3\,dv$. Extend by
zero outside. The resulting $F$ is in $C^{r-1,1}(\mathbb R)$, with
derivatives through $r$ bounded by $B_0$ almost everywhere.
Indeed the Taylor factors and their derivatives have bound $3M$,
and the cutoff has coefficient sum in absolute value at most $210$
and degree seven. The derivatives match at the joins through order
$r-1$.

Let $K(u)=c(\sin u/u)^8$ with integral one.
The bound $\sin u/u\ge1/2$ for $|u|\le1$ gives $c\le128$.
The absolute moments of orders up to four are at most $400$ by
$|\sin u/u|\le\min(1,|u|^{-1})$. The representation
$\sin u/u=\int_0^1\cos(tu)\,dt$ bounds its derivative by $1/2$
on the real line, hence $\|K'\|_1\le128\cdot8(1+1/6)<1200$.
Write
\[
 S_a(x)=\int_{\mathbb R} K(u)F(x-u/a)\,du,\qquad
 L_m=(4S_{2m}-S_m)/3 .
\]
Odd moments vanish and the second moments cancel, so Taylor's
inequality gives $\|L_m-f\|_{[0,1]}\le800 B_0 m^{-r}$.
Also $\|L_m''\|_\infty\le2 B_0$ and
$\|L_m^{(4)}\|_\infty\le4000 B_0 m^{4-r}$.
For $r=3$ differentiate the kernel once after moving three derivatives
onto $F$. For $r=4$ all four may act on $F$.

Use $S_a(z)=a\int_{-1}^2 K(a(z-t))F(t)\,dt$ for continuation.
On $|z|\le2$, $|L_m(z)|\le1152m B_0 e^{32m}$ by the cosine
representation. Truncate the Taylor series at $D=128m$ to get $Q$.
On $[0,1]$ the errors through four derivatives are bounded by
\[
 1152m B_0 e^{32m}\sum_{j>D}j^4 2^{-j}
 \le 3456m B_0 e^{32m}2^{-D/2}\le B_0 m^{-r},
\]
using $j^4\le2^{j/2}$ for $j\ge128$.
Set $P=(1-4\epsilon)Q+2\epsilon$. Then
\[
 \epsilon\le P\le 1-\epsilon,\quad
 \|P-f\|_\infty\le3\epsilon,\quad
 \|P''\|_\infty\le3 B_0,\quad
 \|P^{(4)}\|_\infty\le5000 B_0 m^{4-r}.                 \tag{R1}
\]

\paragraph{Making the coefficients nonnegative.}
For either $G=P$ or $G=1-P$ form the odds polynomial
$g(y)=(1+y)^D G(y/(1+y))$. Its constant and leading coefficients
are positive and it has no nonnegative real zeros. Its negative real
linear factors, and conjugate pairs with nonpositive real part,
already have nonnegative coefficients. For any other pair write the
factor after positive rescaling as $1-2s\cos\theta+s^2$, with
$s=y/|y_0|$ and $0<\theta=\arg y_0<\pi/2$. Put $k=\lceil\pi/\theta\rceil$.
Multiplication by
\[
 H(s)=\sum_{j=0}^{k-2}\frac{\sin((j+1)\theta)}{\sin\theta}s^j
\]
gives $1-\sin(k\theta)s^{k-1}/\sin\theta+
\sin((k-1)\theta)s^k/\sin\theta$. Both $H$ and the product have
nonnegative coefficients and positive extreme coefficients.
The required additional degree for the pair is at most $\pi/\theta$.

Write the corresponding zero of $G$ as $z=y_0/(1+y_0)=u+iv$.
Then $0<u<1$, $v>0$, and
$\tan\theta=v/(u(1-u)-v^2)$ with positive denominator.
Pairs with $v>u(1-u)/D$ cost at most $8D$ each, since
$\theta\ge\arctan(1/D)\ge1/(2D)$.
For the remaining pairs $\theta\ge v$, so the cost is at most $4/v$.
The key issue is to sum these latter costs.

In the convex strip $0\le u\le1$, $|v|\le u(1-u)/D$, every polynomial
of degree at most $D$ is bounded by $e$ times its sup norm on $[0,1]$.
Indeed $2z-1$ belongs to the ellipse with semiaxes
$\cosh(1/D),\sinh(1/D)$, since $(2u-1)^2+4D^2v^2\le1$.
For a polynomial $Q_0$ on $[0,1]$ apply the maximum principle to
$w^{-D}Q_0((2+w+w^{-1})/4)$ outside the unit circle,
including infinity. This gives the bound on the ellipse and hence
throughout its interior. Apply this argument to both derivatives
in (R1).

List the remaining pairs $z_i,\overline z_i$ in increasing order of
$u_i$, counting multiplicities. For two consecutive pairs $i,j$,
the divided difference with nodes $u_i,z_i,\overline z_i,z_j,\overline z_j$
equals $G(u_i)$ divided by the product of the four differences
between $u_i$ and the zeros. Its modulus is bounded by
$\sup|G^{(4)}|/24$ on their convex hull. This is the simplex integral
formula for divided differences, valid for complex polynomials by
integrating along line segments or by checking monomials. Repeated
zeros use their multiplicities. Thus
\[
 \epsilon\le G(u_i)\le
 \frac{5000 e B_0 m^{4-r}}{24}\,
 v_i^2(|u_i-u_j|+v_j)^2,
 \qquad v_i^{-1}\le m^2(|u_i-u_j|+v_j).
\]
Use the next pair for each $i$ and the previous one for the last.
The sum of the spacings is at most two, and the sum of the partner
heights is at most $2(D/2)/(4D)=1/4$. If there is just one pair,
the second divided difference gives
$\epsilon\le(3eB_0/2)v_i^2$, hence $v_i^{-1}\le m^2$.
In all cases the total multiplier degree for one $G$ is bounded by
$4D^2+12m^2$.

Use the product of the multipliers for $P$ and $1-P$ as common
multiplier of their odds polynomials. The two resulting polynomials
have nonnegative coefficients and positive constant and leading terms.
Returning to $x$ by multiplying both by $(1-x)^N$ with $y=x/(1-x)$,
where $N$ is their common degree, gives nonnegative Bernstein
coefficients, and their ratio to their sum gives $P$ and $1-P$.
Here $N\le D+8D^2+24m^2\le140000m^2$.

\paragraph{Rational implementation.}
Elevate to $N=140000m^2$ and rescale the two coefficient arrays jointly
so the coefficients of their sum are bounded above by $1/2$.
The denominator has a strictly positive minimum. A sufficiently small
perturbation to strictly positive rational coefficients with each sum
below one therefore attains error strictly less than $4\epsilon$.
Enumerate such array pairs and grid resolutions together. For
$R=A/(A+B)$ and $d_0$ the smallest coefficient of $A+B$,
$\|R'\|_\infty\le2N/d_0$ by differentiating the Bernstein arrays
and using $0\le R\le1$. Accept a pair once the largest certified grid
discrepancy plus mesh times $M+2N/d_0$ is strictly below $4\epsilon$.
Refine evaluation precision along with the grid. The strict slack
ensures termination. This is an existence and computability bound,
with no claim of efficient search.
\end{proof}
\section{Exact rational series and sharp endpoint bounds}

\subsection{Polynomial approximation on a complex strip}

\begin{lemma}\label{lem:rat-smooth}
Let $r\in\{3,4\}$, $u\in C^{r-1,1}[0,1]$ with values in $[0,1]$
and $\varepsilon=10^{-10}$. For all sufficiently large dyadic $m$,
$a=m^{-r}$, one can choose rational polynomials $P_a$ of degree $O(m)$
satisfying
\[
 \|P_a-u\|_{[0,1]}\le\varepsilon a,\qquad
 \varepsilon a/10\le P_a\le1-\varepsilon a/10
 \quad\text{on }[0,1].
\]
For $0\le j\le4$ and $|z|\le3/2$ they obey
\[
 |P_a^{(j)}(z)|\le C m^{\max(j-r,0)}\exp(Cm|\Im z|).
\]
For $d=m^{-r}$ and $D=2^r d$ we have $|P_d-P_D|\le CD$ on
$[-1/4,5/4]$, and $|P_d(z)-P_D(z)|\le CD\exp(Cm|\Im z|)$
for $0\le\Re z\le1$, $|\Im z|\le1/4$.
\end{lemma}

\begin{proof}
Use the extension $F$ and the polynomial $P$ of the smoothing
argument in Theorem~\ref{thm:rat}, with smoothing scale $l=sm$,
where $s$ is a fixed positive integer chosen so that
$\varepsilon/6 < 1024 B_0/s^r < \varepsilon/5$.
The interval for $s$ has length greater than one by $B_0\ge2^{30}$.
All the real-line smoothing estimates before truncation hold on
$[-1/4,5/4]$ with target $F$. For the complex bounds, write
$w=\xi+i\eta$. Then
\[
 |\sin w/w|\le e^{|\eta|}\min(1,1/|\xi|),\qquad
 |(\sin w/w)'|\le e^{|\eta|}/2 .
\]
Thus $|K(w)|+|K'(w)|\le640 e^{8|\eta|}\min(1,|\xi|^{-7})$.
In the convolution move up to $r$ derivatives to $F$ by integration
by parts. The extra derivative when $r=3$ costs at most a constant
times $l$. Integrating the last bound in $\xi$ gives the desired
estimates before truncation with exponential $e^{16l|\Im z|}$.
For the Taylor tail on $|z|\le3/2$ the derivative errors are at most
\[
 1152l B_0 e^{32l}\sum_{j>128l}j^4(3/4)^j
 =O(l^5 e^{-4l}).
\]
This follows by shifting the summation index and bounding the
remaining fourth moment by $24/(1-3/4)^5$ times $(128l)^4$.
Consequently the same bounds hold after truncation and rescaling.
Both polynomials approximate $F$ on the enlarged real interval to
within $C a$ at their respective scales, by the smoothing error and
the bound on $F$. For the complex difference, expand $P_d-P_D$ to
order $r-1$ at $x=\Re z$. The real derivatives of the difference
there have bounds $O(Dm^j)$ through order $r-1$, by interpolating
that Taylor polynomial on $r$ equally spaced points of $[x,x+1/m]$
and using the bounded real $r$th derivative. The remainder along
the vertical segment is $O(|\Im z|^r e^{Cm|\Im z|})$.
Absorb the fixed powers of $m|\Im z|$ into the exponential.

All estimates persist with slack under sufficiently accurate rational
rounding. For a rational construction one may search at each scale
for a polynomial of degree at most $128l$ meeting the first display strictly, the enlarged
real-interval approximation to $F$ within $100 B_0 a$, and the
derivative bounds on the disk. In the latter tests replace
$e^{16l|\Im z|}$ by $3^{16(j+1)}$ on each band
$j\le l|\Im z|\le j+1$ with a common prefactor
$10^5 B_0(1+s)$ times the indicated power of $m$.
These are finitely many polynomial inequalities over rational data
and give the asserted bounds with a larger fixed constant.
Real approximation can be certified by refining rational grids.
Endpoint derivatives in the extension can be approximated from
one-sided difference formulas exact on polynomials of degree $r-1$,
using the known Taylor remainder. Thus the same extension can be
used at every scale without a choice depending on future polynomials.
\end{proof}
\subsection{Counting conjugate roots near a degenerate endpoint}

The following estimate will be used for exact mixtures. For a zero
$z=x+iv$ with $0<x<1$ and $v>0$, the extra degree needed to clear
its conjugate pair, by the odds multiplier above, is
$O(1+x(1-x)/v)$. In fact only pairs with positive real part in
the odds variable require a multiplier, and then the tangent of
their argument is at least $v/(x(1-x))$.

\begin{lemma}\label{lem:edge-roots}
Fix $r\in\{3,4\}$ and $0<\gamma<1$. For each integer $m\ge2$
consider a bounded number of polynomials $P$ which on $[0,1]$ satisfy
\[
 c m^{-r}\le P\le C,\qquad |P''|+|P'''|\le C,
 \qquad |P^{(4)}|\le C m^{4-r}.
\]
Suppose the last estimate also holds for $0\le\Re z\le1$,
$|\Im z|\le1/m$. Let a multiset of points $z=x+iv$ with
$0<x\le m^{-\gamma}$ and $0<v\le1/m$ have at most
$O((\log m)^b)$ members per cell $j/m\le x<(j+1)/m$.
Suppose at each such point at least one of the relative changes
\[
 |z/x-1|,\qquad |P(z)/P(x)-1|
\]
is at least $c'(\log m)^{-a}$, with $a,b\ge0$ fixed.
Then $\sum_z(1+x/v)=O(m^2)$, counting multiplicities.
The same assertion holds at the other end by reflection.
\end{lemma}

\begin{proof}
All estimates are for sufficiently large $m$. Put
\[
 L(x)=m+x^{-1}
 +\sum_P\sum_{j=1}^3 (|P^{(j)}(x)|/P(x))^{1/j}.
\]
By Taylor's formula on the vertical segment all the relative changes
are $O(vL(x))$ if $vL(x)\le1$. Here the fourth order remainder
after division by $P(x)$ is $O((mv)^4)$. Thus
$v^{-1}\le C'(\log m)^a L(x)$.
A crude bound everywhere in this region is
$L(x)=O(x^{-1}+m^2)$. For the first derivative use nonnegativity
at $x\pm s$ with $s=\min(x,m^{-2})$. Taylor's inequality gives
$|P'(x)|/P(x)\le s^{-1}+Cs/(2P(x))$, which suffices.
The first cell therefore costs $O(m(\log m)^{a+b})$.

For the other occupied cells select a point where $L(x)$ is largest
among their members. We claim
\[
 \sum_{\rm selected}L(x)=O(m^2(1+\log m)^2).
\]
The terms $m+x^{-1}$ already meet this bound. For each fixed $P$
group the selected points by parity of cell number and by a dyadic
range $E\le P(x)<2E$. There are $O(1+\log m)$ groups.
In each group order the points increasingly. Except at the last
point put $h$ equal to the gap to the next point. We have $h\ge1/m$.
There are only $O(1+\log m)$ exceptional points with $h>x/2$,
since then the next coordinate increases by a factor at least $3/2$.
Use the crude bound for these and the last point.

For every remaining point consider the cubic Taylor polynomial of
$P(x+hu)$ at $u=0$ on $[-1,2]$. The underlying interval is inside
$[0,1]$ for large $m$. Its remainder is at most $C_1m^{4-r}h^4$.
The norm of this cubic on $[-1,2]$ is at most $C_2(E+m^{4-r}h^4)$.
Here is a quantitative proof that we will also use at the critical endpoint. Divide the cubic by $E+C_1m^{4-r}h^4$ and call the result $Q$. We have $Q\ge-1$ on $[-1,2]$ and $|Q(0)|,|Q(1)|\le2$. For every polynomial of degree at most three, checking the four monomials gives
\begin{equation}\label{eq:cubic}
 Q(-1)+16Q(1/2)+Q(2)=9(Q(0)+Q(1)).
\end{equation}
Thus $Q(-1)$ and $Q(2)$ are each at most $53$ and at least $-1$. Interpolating at $-1,0,1,2$ bounds its norm and all coefficients by absolute constants. The same proof works if the two sample values are bounded by a fixed multiple of $E$ and if the direction of the gap is reversed.

Coefficient bounds in this fixed polynomial space now give, for
$j=2,3$,
\[
 \frac{|P^{(j)}(x)|}{P(x)}
 \le C_3(h^{-j}+m^4 h^{4-j})\le C_4(m^2 h)^j .
\]
For $j=1$, use nonnegativity at $x\pm1/(m^2h)$ together with
these bounds and the fourth derivative remainder to get
$|P'(x)|/P(x)\le C_5 m^2 h$. The sum of all gaps in a group
is at most one. This proves the claim.
Multiplying by $m^{-\gamma}(\log m)^{a+b}$ proves the lemma,
since $x\le m^{-\gamma}$ and every fixed power of the logarithm
is absorbed by $m^\gamma$.
\end{proof}

\subsection{A construction with a prescribed geometric tail}

\begin{theorem}\label{thm:rat-series}
Let $r=3$ or $4$, and let $f\in C^{r-1,1}[0,1]$ take values in $[0,1]$.
Suppose $\min(f,1-f)\ge2c[x(1-x)]^A$ on $[0,1]$ for some integer
$A\ge1$ and rational $0<c<1/8$. Then $f$ has a probability mixture
of rational experiments of the form in Theorem~\ref{thm:rat}.
After the component indexed by $m$ (large consecutive dyadic $m$)
the remaining mass is exactly $m^{-r}$ and each component has degree
$O(m^2)$. In particular the mass beyond degree $N$ is $O(N^{-r/2})$.
Independent repetitions can have arbitrarily large expected cost.
\end{theorem}

\begin{proof}
Write $w=[x(1-x)]^A$ and $u=(f-cw)/(1-2cw)$, so $u,1-u\ge cw$.
Use Lemma~\ref{lem:rat-smooth} with $\epsilon=10^{-10}$.
For $a=m^{-r}$ write $P_a^+=P_a$, $P_a^-=1-P_a$,
$y^+=u$, $y^-=1-u$. For each sign and endpoint $e$ estimate $y^\pm(e)$
within $a/100$. Let $w_\pm$ be the product of the factors
$|x-e|^A$ (the polynomials $x^A$ or $(1-x)^A$) over endpoints where that estimate is less than $0.11a$.
The weights depend on $a$ and eventually stabilize. No zero test
is needed. Let $K\ge1$ bound the Lipschitz constant of $u$.
When $y^\pm\ge a/5$, each retained endpoint is at distance at least
$0.08a/K$ and $w_\pm\ge(0.08a/K)^{2A}$. When $y^\pm\le a/20$,
each omitted endpoint is at distance at least $0.05a/K$ and
$w_\pm\le (20K/a)^{2A}w$.

\paragraph{The rational cutoff.}
Set $m_a=a^{-1/r}$ and $L_a=100(A+1)\log_2 m_a$, an integer. Define
\[
 J_a^\pm=w_\pm(10P_a^\pm/a)^{L_a},\quad
 R_a^\pm=\frac{(P_a^\pm)^2}{P_a^\pm+a/2}\frac{J_a^\pm}{1+J_a^\pm},
 \qquad
 G_a^\pm=(1-a)\left(cw+(1-2cw)\frac{R_a^\pm}{R_a^++R_a^-}\right).
\]
Then $G_a^++G_a^-=1-a$. We show that both sequences increase
as $a$ decreases on these levels. Put $d=m^{-r}$ and $D=2^r d$.
Work with either sign and write $y=y^\pm$. All estimates below are
uniform over the interval for sufficiently large dyadic $m$.
If $y\ge a/5$, then $10P_a^\pm/a\ge1.9$ and the cutoff
$J/(1+J)$ differs from one by at most $m_a^{-20}$, by the bound on $w_\pm$.
If $y\le a/20$, then $R_a^\pm\le a w m_a^{-20}$ since
$10P_a^\pm/a\le0.51$. In particular $R_a^++R_a^-\ge1/3$.

For the uncut functions put
\[
 h_a(y)=y^2/(y+a/2),\qquad
 Z_a(y)=(1-a)h_a(y)/(h_a(y)+h_a(1-y)).
\]
The denominator $S$ belongs to $[1-a,1]$.
If $D\le10^{-4}$ and $y\ge D/20$, then $-\partial_a Z_a(y)\ge10^{-3}$
for $d\le a\le D$. Indeed
\[
 -\partial_a Z_a(y)=\frac{h_a(y)}S+
 \frac{(1-a)h_a(y)h_a(1-y)}{S^2}
 \left(\frac1{2y+a}-\frac1{2(1-y)+a}\right).
\]
For $y\ge1/4$ the second term is bounded below by
$-h_a(y)/(2S)$. For smaller $y$ the parenthesis is at least
$0.6/(2y+a)$, $h_a(1-y)\ge0.74$ and
$h_a(y)/(2y+a)\ge1/242$. Also $|h_a'|\le1$ in its argument.

Consequently when $D/20\le y\le1/2$ the fine cutoff for both signs
and the coarse cutoff for the opposite sign differ negligibly from
one. The remaining coarse cutoff only reduces the coarse fraction.
Replacing the polynomial arguments by the target changes each uncut
normalized value by at most $10\epsilon D$. Hence
$G_d^\pm-G_D^\pm\ge 10^{-4}D$ in this case. For $y>1/2$ the
possibly active coarse cutoff of the opposite sign would work in
the wrong direction. When $1-y\ge D/5$ all cutoffs are negligible.
When $1-y<D/5$, use instead
$G_d^\mp-G_D^\mp\le c w(D-d)+3(1-y+2\epsilon D)$
by $R_d^++R_d^-\ge1/3$. Subtract from $D-d$ to get the same
lower bound. Finally, for $y<D/20$, the coarse term apart from
the baseline is at most $C D w (m/2)^{-20}$ and the fine term is
nonnegative. We obtain
\[
 G_d^\pm-G_D^\pm\ge
 \begin{cases}
 10^{-4}D & y\ge D/20,\\
 c w D/2 & y<D/20.
 \end{cases}                                                    \tag{R2}
\]
The increasing limits are $f$ and $1-f$ by the formulas, including
at the endpoints. We can therefore normalize the increments by
$D-d$, and the first pair by $1-a$, to get experiments with the
claimed weights. It remains to control their Bernstein degrees.

\paragraph{The zeros to be counted.}
Write $R_a^\pm=U_a^\pm/V_a^\pm$ with
$U=(P_a^\pm)^2J$ and $V=(P_a^\pm+a/2)(1+J)$.
Clear the denominators of both increments using the same multiplier
$T_d T_D$, where $T_a=U_a^+V_a^-+U_a^-V_a^+$.
This gives two polynomials of degree $O(m\log m)$, positive on the
open interval, with sum $(D-d)T_dT_D$. We bound the total extra
degree from the conjugate pairs of each as in Theorem~\ref{thm:rat}.
Zeros at zero or one are harmless factors $x$ or $1-x$.
For the remaining zeros $z=x+iv$ with $0<x<1$, $v>0$, the cost is
$O(1+x(1-x)/v)$. All other pairs have nonpositive real part in odds
coordinates.

We use two consequences of the ellipse estimate in
Theorem~\ref{thm:rat}. A polynomial of degree $O(m)$ bounded by $B$
on $[-1/4,5/4]$ is bounded by $C B\exp(Cm|\Im z|)$ on
$-1/8\le\Re z\le9/8$, $|\Im z|\le1/10$, since on this smaller real
interval the ellipse parameter can be taken to be $C|\Im z|$.
Cauchy's inequality therefore bounds the derivative by $C m B$
within distance $1/m$ of $[0,1]$. In particular
\[
 |(P_d-P_D)'(z)|\le C mD
 \quad\text{there}.
\]
Here and below $C$ may change. On disks of radius $4/m$ centered on
$[0,1]$ the cleared polynomials have modulus at most
$\exp(C(\log m)^2)$ by the displayed rational formulas.
At the centers of the $m$ equal cells of $[0,1]$, their values are
at least $m^{-C}$ by (R2), $T_a=(R_a^++R_a^-)V_a^+V_a^-\ge a^2/12$
and $w\ge (4m)^{-A}$. Jensen's disk bound therefore gives
$O((\log m)^2)$ zeros per cell with $v\le1/m$, counting multiplicity.
The bound used here is that the number inside half the radius is
at most $\log_2(\sup|F|/|F(\mathrm{center})|)$ for an analytic $F$.

\paragraph{The interior.}
Put $\gamma=1/(8A)$. For $m^{-\gamma}\le x\le1-m^{-\gamma}$ we have
$y^\pm\ge c' m^{-1/8}$. In a disk of radius
$4\lambda\log(m)/m$ about $x$, for a sufficiently small fixed
$\lambda>0$, the $P_a^\pm$ change by at most $O(m^{-1/2})$ by the
ellipse bound on their derivatives. The weights $w_\pm$ stay
comparable in modulus to their values at $x$. Thus both cutoffs
differ from one by $O(m^{-20})$ also in this disk. All denominators
are nonzero there and
\[
 G_a^\pm=(1-a)cw+
 (1-2cw)\left(P_a^\pm-a/2+O(a^2 m^{1/8}+m^{-20})\right).
                                                               \tag{R3}
\]
Indeed $h_a(P)=P-a/2+O(a^2/|P|)$, and the sum of the two leading
terms is $1-a$. The analytic increments are bounded in modulus
by a constant there and have central values at least $10^{-4}D$.
Covering the real interval by $O(m/\log m)$ disks and using Jensen
on each shows that only $O(m)$ zeros have $v\le\lambda\log(m)/m$.
Moreover no such zero has $v\le c_0/m$ for a sufficiently small
constant $c_0>0$, by (R3), the derivative bound on $P_d-P_D$ and
(R2). The remaining $O(m\log m)$ zeros each cost $O(m/\log m)$,
so the interior cost is $O(m^2)$.

\paragraph{The two endpoint regions.}
Consider $0<x\le m^{-\gamma}$, the other endpoint being symmetric.
Any pairs with $v\ge c_0/m$ already cost in total
$O(m\log(m)(1+m^{1-\gamma}/c_0))=O(m^2)$ for fixed $c_0>0$.
We verify the relative change hypothesis in Lemma~\ref{lem:edge-roots}
on the remaining pairs for $a=d,D$, with both signs of $P_a^\pm$.

Suppose that $v<c_0/m$ and all relative changes in that lemma
are at most $\kappa/\log(m)$, for a small fixed $\kappa>0$.
The relative changes of $w,w_\pm$ are then $O(\kappa)$.
Taking powers in $J$ costs only $O(\kappa)$ relatively because
$L_a=O(\log m)$ and $|(1+b)^L-1|\le e^{L|b|}-1$.
Sums of quantities positive at $x$ preserve relative error bounds,
and any fixed number of products and quotients preserve them up to
constant factors. Thus $T_a$ stays nonzero and
$R_a^\pm/(R_a^++R_a^-)$ changes relatively by $O(\kappa)$.

If the smaller $y$ is less than $D/5$, its normalized terms at both
scales are $O(D)$, so its increment changes by $O(\kappa D)$.
The other increment changes by the opposite amount. This suffices
by (R2) except for the smaller sign when $y<D/20$. In that case
the increment is a sum of a positive baseline $cw(D-d)$, a positive
fine term, and a subtracted coarse term of size $o(wD)$ at $x$.
All three change relatively by $O(\kappa)$, precluding cancellation.

If both target values are at least $D/5$, then both cutoffs remain
within $O((m/2)^{-20})$ of one at $z$, by the relative bounds on $J$.
In the uncut formula the correction $Z_a(P)-P$ changes by
$O(\kappa a)$. To see this, write
$e_a(P)=a^2/(4P+2a)$, $E=e_a(P)+e_a(1-P)$, so that
\[
 Z_a(P)-P=-a/2+e_a(P)
          -\frac{E}{1-a+E}\big(P-a/2+e_a(P)\big).
\]
Each $e_a$ is $O(a)$ with relative change $O(\kappa)$.
The leading difference $P_d-P_D$ changes by $O(c_0D)$.
Thus either increment changes by $O((c_0+\kappa)D)+o(D)$.
Choosing both constants sufficiently small excludes zeros by (R2).
Lemma~\ref{lem:edge-roots} now bounds the total cost in these regions
by $O(m^2)$, as claimed.

\paragraph{Rationality and implementation.}
For each pair of cleared polynomials multiply both odds polynomials
by the product of the nonnegative multipliers from
Theorem~\ref{thm:rat}. This handles both signs simultaneously.
The first level requires only a fixed finite degree by the same
factor argument. To keep the ratio exact, search in increasing
multiplier degree for a polynomial with nonnegative coefficients,
constant and leading coefficients at least one, and both products
coefficientwise nonnegative. These are rational linear inequalities.
Real feasibility implies rational feasibility by elimination.
One can rescale a feasible real multiplier to meet the endpoint
constraints. Returning to Bernstein form preserves the ratio and
the denominator is positive even at the endpoints. Common rational
rescaling puts all coefficients of the two products and their sum
in $[0,1]$. The probability weights telescope as asserted.

For effective evaluation assume supplied smoothness bounds, $A,c$
and effective evaluations. For the first scale $a=m^{-r}$ it suffices
to require $a<10^{-4}$ and
\[
 (0.08a/K)^{2A} (1.9)^{L_a}\ge m^{20},\quad
 (20K/a)^{2A}(0.51)^{L_a}\le m^{-20},\quad
 10 m^{-20}<\min(c/100,\epsilon a).
\]
Each holds thereafter and gives the slack used in the real inequalities.
The degree search needs only these real tests and rational arithmetic.
The complex estimates prove its asymptotic degree bound.
\end{proof}
\subsection{A sharp endpoint exponent for rational approximation}

\begin{theorem}\label{thm:rat-sharp}
Let $r>4$ be integral, $f\in C^{r-1,1}[0,1]$ take values in $[0,1]$,
and suppose $\min(f,1-f)\ge c[x(1-x)]^A$, $c,A>0$.
Write $A_0=r^2/(r-4)$. Positive rational approximation to error
$O(N^{-r/2})$ with numerator and denominator of Bernstein degree $N$
is guaranteed if $A\le A_0$. The exact mixture conclusion of
Theorem~\ref{thm:rat-series} holds throughout this same range, including $A=A_0$.
For $A>A_0$ even the approximation assertion can fail.
\end{theorem}

\begin{proof}
For the negative result use the rational obstruction with
$2r/(r-4)<b<(A-r)/2$ rational and indices $j$ divisible by
its denominator. For the positive results it suffices to take $A=A_0$, since increasing $A$ weakens the hypothesis. We use $A$ for $A_0$ from now on. First we handle a single rational approximant. The exact mixture then requires a new argument for the differences at successive scales. Throughout the proof constants may depend on $r,c$ and the fixed target, but not on $m$, a dyadic band, or an individual root.

\paragraph{Smoothing to higher order.}
Lemma~\ref{lem:rat-smooth} extends to these $r$, with
$|P_a^{(j)}(z)|\le C\exp(Cm|\Im z|)$ for $0\le j\le r$,
and the extra real estimates
\[
 |P_a^{(j)}-u^{(j)}|\le C m^{j-r}\quad(0\le j<r)
 \quad\text{on }[0,1].
\]
Use instead a cutoff with derivative proportional to
$t^{r-1}(1-t)^{r-1}$, and kernel proportional to
$(\sin t/t)^{2r+2}$. Combine smoothings at scales $il$ for
$i=1,\ldots,r$ with weights interpolating evaluation at zero from
the points $1/i$. Their sum is one and the moments through $r-1$
of positive order cancel. The Taylor bound applied to each derivative
through $r-1$ gives the stated rates before truncation. On $|z|\le2$
the growth bound is $Cl\exp(4r(r+1)l)$ by the same integral.
Taylor truncation at $100r(r+1)l$ has exponentially small error
through $r$ derivatives on $|z|\le3/2$ by Cauchy's coefficient bound.
Choose $l=sm$ with fixed $s$ large enough that the uniform error
on $[0,1]$ is below $\varepsilon a/20$. Replace $Q$ by
$(1-\varepsilon a/2)Q+\varepsilon a/4$, and perturb rationally
within the margins as in Lemma~\ref{lem:rat-smooth}.
The estimates for the difference on the enlarged interval persist. For clarity, the smoothing bound there follows by applying the moment cancellations to the fixed extension and each of its first $r-1$ derivatives. For order $j$ the remainder is bounded by $C|u/l|^{r-j}$ in the integral and the absolute moment is finite. For complex bounds, transfer up to $r$ derivatives to the extension in the integral, as in Lemma~\ref{lem:rat-smooth}. Rational perturbations can be taken small in the coefficient norm weighted by $2^j$ at monomial degree $j$, which controls all fixed derivatives on $|z|\le3/2$. One can also use the finite search there, adding the derivative approximation tests on the real interval with slack. A computable upper bound for the normalization of the new kernel is $2^{2r+1}$, by integration on $[-1,1]$.

Use these polynomials first with $u=f$. Denote either $P_a$ or
$1-P_a$ by $P$, and its target side by $F$. Then
$P(x)\ge c'(F(x)+m^{-r})$. Work at the left endpoint, the right
being symmetric. Zeros whose heights $v$ satisfy $v\ge c_0 x/m$
cost at most $O(m)$ each for $x\le1/2$, hence $O(m^2)$ in total.
There are no lower zeros over any compact interior interval for
large $m$. If $F$ at zero has leading order $\nu<r$, including $\nu=0$
for a nonvanishing value, then
\[
 |P^{(j)}(x)|\le C(x^{\max(\nu-j,0)}+m^{j-r})\quad (1\le j<r).
\]
In particular $|P^{(j)}(x)|/P(x)\le C(x^{-1}+m)^j$
by the lower bound $P(x)\ge c'(x^\nu+m^{-r})$ near zero.
The vertical Taylor estimate, including the bounded $r$th derivative
for $v\le 1/m$, excludes zeros below $c_0 x/m$ for small $c_0$.
If all derivatives through order $r-1$, including the value, vanish, the same argument works
on $x\le1/m$ with $\nu=r$ and $P(x)\ge c'm^{-r}$.

\paragraph{Flat endpoints.}
For $x\ge1/m$ group the remaining flat-endpoint zeros by
$T/2<x\le T$ with dyadic $T$. Put $E_T=m^{-r}+T^A$.
For $0\le x\le 2T$ near this endpoint and $|v|\le1/m$,
Taylor expansion gives $|P^{(j)}(x+iv)|\le C T^{r-j}$ for
$j=2,3,4$. On the real band $P(x)\ge c'E_T$.
Pair successive zeros within the band as in Theorem~\ref{thm:rat},
using the preceding partner for the last. The fourth divided
difference gives
\[
 1/v_i\le C\sqrt{T^{r-4}/E_T}\,(|x_i-x_j|+v_j).
\]
Because $v_j\le c_0 T/m$ and there are $O(m)$ zeros, the sum of
the parenthesized terms is $O(T)$. A solitary pair instead satisfies
$1/v_i\le C\sqrt{T^{r-2}/E_T}$.
The extra cost is at most a constant times $T\sum_i 1/v_i$. In the single-pair case multiply the last estimate by $T$. In the multiple-pair case the sum of partner heights and gaps contributes another factor $O(T)$. Thus the extra cost above a constant per root is bounded by
$C T^{r/2}/\sqrt{E_T}$ on each band. Summing the two geometric
progressions on either side of $T=m^{-r/A}$ gives
$O(m^{(r/2)(1-r/A)})=O(m^2)$, including equality. The same multiplier
argument gives the rational approximants.

\paragraph{The adjustment needed for exact mixtures.}
For the remaining assertion use the smoothing polynomials directly on
$f$, with the two signs denoting $P_a^+=P_a$, $P_a^-=1-P_a$,
$y^+=f$, $y^-=1-f$. Keep the notation $d=m^{-r}$, $D=2^r d$.
The power of order $\log m$ used in Theorem~\ref{thm:rat-series}
can lose a logarithmic factor in the degree at the critical exponent.
We replace it by a product in which only a bounded number of factors
matter when $x\asymp m^{-r/A}$ and $y\asymp d$. The rest of this proof first verifies positivity on the real interval, then excludes zeros on narrow vertical segments. Finally we group the remaining low zeros by location and value and count them on disks whose radii depend on local derivatives.

Put $B=2r^2$, $b=B/A=2(r-4)$ and $\eta=10^{-9}$. For each sign
choose nonnegative rational lower estimates $\xi_{a,e}$ for $y(e)$,
$e=0,1$, within $a/100$, increasing weakly as $a$ decreases.
One can use running maxima. Suppressing the sign, put
\[
 s_a=c_*(x+\xi_{a,0})(1-x+\xi_{a,1}),\qquad
 \tau_a=\frac{s_a^B}{s_a^B+a^b}.
\]
Choose a small rational $c_*>0$ so that $s_a^A\le 2^{-r}y$
at both signs for all scales. Indeed, for $x\le1/2$,
$x\le 2(y/c)^{1/A}$ and $\xi_{a,0}\le y+Kx$ with $K$ a Lipschitz
bound. The other end is symmetric. If $y\ge a/5$ both linear factors
in $s_a$ are at least $c_1a$ for some fixed positive $c_1$ by the
same Lipschitz bound and the endpoint precision. Choose $L_a=O(\log m_a)$
so that $2^{L_a}\tau_a\ge1$ whenever $y\ge a/5$, using this lower
bound and $m_a=a^{-1/r}$. For example, use the first nonnegative
integer with $2^{L_a}\ge1+a^b/(c_*c_1^2a^2)^B$.

With $q=10P_a^\pm/a$ and $\tau=\tau_a^\pm$ define
\[
 J=\tau^2 q^{100}\prod_{i=0}^{L_a}
        \left(1+\frac{q^6}{1+2^i\tau}\right),\qquad
 R_a^\pm=h_a(P_a^\pm)\frac{J}{1+J}+\eta a\tau,\qquad
 G_a^\pm=(1-a)\frac{R_a^\pm}{R_a^++R_a^-}.
 \tag{R4}
\]
Here $h_a(P)=P^2/(P+a/2)$ as before. In inequalities involving $D$ and $d$, use only levels with $D\le10^{-4}$. Use $\varepsilon=10^{-10}$ in the smoothing bound. In particular $P_a^\pm\ge\varepsilon a/10$ and $|P_a^\pm-y^\pm|\le\varepsilon a$. The following observations will
also be useful for complex perturbations.
\begin{itemize}
\item If $y\ge a/5$ then $q\ge1.9$. For $0\le i\le\lfloor\log_2(1/\tau)\rfloor$
the product factors are at least $4$. Thus $J\ge q^{100}$.
Even if $q,\tau$ vary relatively by at most $10^{-3}$ in the
complex plane, these particular factors have modulus at least $4$
and all others have modulus at least one, since the added terms
have positive real part. In this case $|J|\ge (0.99q)^{100}$,
with $q$ on the right the original real value.
Hence on the real interval $|R_a^\pm-h_a(y)|\le 10^{-8}a$. Indeed $h_a$ is $1$-Lipschitz on $[0,\infty)$ and the loss from the cutoff is at most $Pq^{-100}=a q^{-99}/10$. The nonnegative additive term is at most $\eta a$.
\item If $y\le a/20$ then $q\le0.51$. The product is at most
$4/\tau$ for $\tau>0$. Indeed up to the same index each factor
is at most $2$, and the sum of the added terms thereafter is at most
$2(0.51)^6$. Thus $J\le4\tau q^{100}$ and $h_a(P)J\le (4/10)a\tau(0.51)^{101}\le\eta a\tau$. It follows that
$\eta a\tau\le R_a^\pm\le 2\eta a\tau$, including $\tau=0$.
\item On the whole interval $1/3\le R_a^++R_a^-\le2$ for small $a$,
using the larger side for the lower bound and $h_a(P)\le P$
for the upper bound.
\end{itemize}

For $y\ge D/20$ the first line of (R2) holds again.
Indeed, for $D/20\le y\le1/2$ both fine terms and the opposite coarse
term agree with $h_a$ at the corresponding target up to $10^{-8}a$.
The coarse term of the chosen sign is at most $h_D(y)+10^{-8}D$.
Use monotonicity of the fraction in this term and the derivative
estimate for $Z_a$ in Theorem~\ref{thm:rat-series}. For $y>1/2$ the
same comparison works if $1-y\ge D/5$. Otherwise the opposite
increment is at most $3(D/5+10^{-8}D)$, and the two increments
sum to $D-d$.

If $y<D/20$, then $s_d^A\le d/20$, so $s_d^B/d^b\le1/400$.
Since $s_d\ge s_D$, this gives $d\tau_d\ge16D\tau_D$,
since for $s_D>0$ we have
\[
 \frac{d\tau_d}{D\tau_D}
 \ge \frac{(D/d)^{b-1}}{1+s_d^B/d^b}\ge\frac{32}{1+1/400}.
\]
If $s_D=0$ the comparison is automatic. The upper estimate from $y\le a/20$ is used at the coarse scale only. The fine scale needs just $R_d^\pm\ge\eta d\tau_d$. Consequently
\[
 G_d^\pm-G_D^\pm\ge \eta d\tau_d/10,\qquad
 G_D^\pm\le (4/5)G_d^\pm .                                      \tag{R5}
\]
Indeed $G_d^\pm\ge(1-d)\eta d\tau_d/2$ and
$G_D^\pm\le6\eta D\tau_D$. Now $6/16< (4/5)(1-d)/2$ and $(1-d)/2-6/16>1/10$. Both terms vanish if $\tau_d=0$.
Thus $G_a^\pm$ increase to their targets, and we normalize differences
as before. The occasional vanishing terms are at endpoints only.

\paragraph{Polynomial degrees and the interior region.}
Clear (R4) as follows. Write $J=N/H$ by putting $U=s_a^B$,
$V=U+a^b$ and using
\[
 H=V^2\prod_{i=0}^{L_a}(V+2^iU),\qquad
 N=U^2q^{100}\prod_{i=0}^{L_a}(V+2^iU+Vq^6).
\]
The cleared expressions for $R=M/W$ are
\[
 W=(P+a/2)(H+N)V,\qquad
 M=P^2NV+\eta aU(P+a/2)(H+N).
\]
In $G_a$ the common denominator is $M^+W^-+M^-W^+$.
Multiply the increments by the two common denominators, obtaining
two polynomials of degree $O(m\log m)$ with positive sum on $[0,1]$.
The previous argument with odds and rational linear inequalities
applies once we bound the sum of the costs $1+x(1-x)/v$ of their
roots $x+iv$ with $0<x<1$, $v>0$.

Put $\gamma=1/(8A)$. On $m^{-\gamma}\le x\le1-m^{-\gamma}$
use the disks of radius $4\lambda\log(m)/m$ from Theorem~\ref{thm:rat-series}.
Here $y^\pm\ge c' m^{-1/8}$, $\tau_a=1+o(1)$ and $P_a^\pm$
vary relatively by $o(1)$ on the disks. All $W$ are nonzero there.
The saturation bound on $J$ gives, on the disks,
\[
 R_a^\pm=P_a^\pm-a/2+\eta a\tau_a^\pm+O(a^2m^{1/8}),
 \qquad R_a^++R_a^-=1+O(a).
\]
In particular the common denominators are nonzero, the analytic
increments are bounded, and the terms $G_a^\pm-P_a^\pm$ are
$O(D)$ there. By Cauchy's estimate the latter terms change by $o(D)$
within distance $1/m$ of the center. The derivative bound
$|(P_d-P_D)'|\le CmD$ thus excludes zeros up to height $c_0/m$
for small $c_0$. As before Jensen's bound gives $O(m)$ zeros to
height $\lambda\log(m)/m$, at total cost $O(m^2)$, and the higher
zeros also cost $O(m^2)$.

\paragraph{Relative changes near zero.}
Consider $0<x\le m^{-\gamma}$, the other end being identical.
Zeros of height at least $c_0/m$ cost $O(m^{2-\gamma}\log m)$
in total. We specify the excluded heights below this. A side with
$y(0)>0$ is bounded away from zero, and all its $W$ are nonzero
under sufficiently small relative changes of the factors of $s_a$
and of $P$. If both targets are positive at zero the interior
expansion above still holds for $v\le c_0/m$ and $v\le c_0 x$,
with $\tau_a$ bounded and varying by $O(c_0)$.
The increment is nonzero there by the derivative bound and (R2).
Here the expansion of $G_a-P_a$ has variation $O(c_0D)+o(D)$
by direct substitution in the fraction.

Suppose now that $y(0)=0$ for the small side. Then $s_a\asymp x$
for this side. Put
\[
 \mathcal H(x)=1+\left|\log(x/m^{-r/A})\right|+
                       \log(1+y(x)/d).
\]
The small-side $J$ changes relatively by $O(\kappa)$ if $P_a^\pm$
of this side and $x$ change relatively by at most $\kappa/\mathcal H(x)$
for a sufficiently small constant $\kappa>0$. Indeed this bounds
the relative change of $\tau$ up to a constant. The sum over
product factors of the weights
$\min(1,q^6/(1+2^i\tau))$ is
$O(1+\log(1+q)+\log(1/\tau))=O(\mathcal H(x))$
by a geometric tail. More precisely, set $b_j=q^6/(1+2^j\tau)$ at the real point. If $q$ and $\tau$ vary relatively by at most $\omega<1/10$, their factor $1+b_j$ varies relatively by at most $C\omega\min(1,b_j)$, uniformly in $j$. For the product the relative change is therefore bounded by
$\exp(C\omega\sum_j\min(1,b_j))-1$. The indices up to $\log_2((1+q^6)/\tau)$ cost one each, and the remaining geometric tail is bounded. Since $s_a\asymp x$ on this side, $\log(1/\tau)=O(1+|\log(x/m^{-r/A})|)$. Taking $\omega=O(\kappa/\mathcal H(x))$ gives the claim. For extremely small $x$ one can instead bound the sum by the actual number $L_a+1$ of factors.
It also proves nonvanishing of $W$ for the small side.
The large side has the saturated estimate above since $P$ stays
close to one. The two normalizing sums stay nonzero.

For $v\le c_0/m$ with these relative bounds at $z=x+iv$, if
$y<D/20$ use (R5) and the relative stability of each positive term
to exclude zeros of the small increment. Both terms are $O(D)$ by $R_a^\pm\le P_a^\pm+\eta a$, so
the other increment stays nonzero too for small enough $\kappa$.
If $D/20\le y\le D/5$, both small terms are again $O(D)$ and
the first line of (R2) applies to both signs. Finally if $y\ge D/5$,
the two corrections $G_a^\pm-P_a^\pm$ change by $O(\kappa D)$.
For details, $h_a(P)-P=-a/2+a^2/(4P+2a)$ changes by $O(\kappa a)$,
as do $\eta a\tau$ and $h_a(P)/(1+J)$ on the small side by
saturation and the relative bound on $J$. On the large side the
last term is $o(a)$ uniformly, which is sufficient. Substituting
$R^\pm=P^\pm+O(a)$ in the sum and quotient proves the correction
estimate up to $o(D)$. The leading difference varies by $O(c_0D)$
as before. Throughout, constants can be chosen first for the
relative errors and then for $c_0$. Thus the indicated region
contains no roots of either cleared polynomial.

For a nonflat vanishing side, or a flat one with $x\le1/m$, the
derivative estimates above show that $v^{-1}\le C(m+1/x)\mathcal H(x)$
at a low root. When $x<1/m$ replace $\mathcal H$ in this assertion
by $C\log m$, since the number of actual factors in the product
is $O(\log m)$. The total cost here, including all nonflat cases,
is $O(m\log^2(m)(1+m^{1-\gamma}))=O(m^2)$.
\paragraph{Counting at a flat endpoint without a logarithmic loss.}
It remains to treat the small flat side in $1/m\le x\le m^{-\gamma}$.
Use the same dyadic bands $T/2<x\le T$ as above, further grouped by
$E\le y(x)+d<2E$ with dyadic $E$. Write
\[
 Q=\sqrt{T^{r-4}/E},\qquad H_0=1+|\log(T/m^{-r/A})|+\log(E/d)+\log 2 .
\]
Thus $E\ge c'(T^A+d)$ and $\mathcal H(x)\asymp H_0$ in this group.
For the two small-side polynomials $P=P_d,P_D$ use
\[
 L(x)=m+\sqrt Q+
      \sum_P\sum_{j=1}^3 (|P^{(j)}(x)|/E)^{1/j}.
\]
Here $P(x)\asymp E$ at both scales, since $P_a(x)\ge \varepsilon a/10$, the smoothing error is at most $\varepsilon a$, and $D/d=2^r$ is fixed. The fourth derivative bound $CT^{r-4}$
and Taylor's formula give the required relative control for $v\le c_2/(H_0 L(x))$. In detail, the relative change is at most $C\sum_{j=1}^4(v L(x))^j$ because $L^4\ge Q^2=T^{r-4}/E$. The relative change in $x$ is at most $mv$ since $x\ge1/m$. The same bound therefore enforces both tests for $c_2$ sufficiently small. In particular every low root in the group
has $v^{-1}\le C H_0 L(x)$.

We give the details of the grouping of real projections, since a
uniform cell count of order $(\log m)^2$ would lose the endpoint.
First,
\[
 L(x)\le C(m+TQ),\qquad
 L(x)\le C(m+h^{-1}+Qh)                                      \tag{R6}
\]
where the second estimate holds whenever another point of the same
group is at distance $0<h\le T/8$. For the first, use
$E\le CT^r$, the second and third derivative bounds $CT^{r-j}$,
and nonnegativity at $x\pm c/(TQ)$ to bound $|P'|/E$. In fact $T^2Q\ge c'>0$ by $E\le CT^r$, so this displacement is at most $T/8$ for small fixed $c$. The second derivative divided by $E$ is $O(T^2Q^2)$ there. The first derivative divided by $E$ is consequently $O(TQ)$. Also $T^{r-3}/E=TQ^2=O((TQ)^3)$ and $\sqrt Q=O(TQ)$.
For the second, orient the line toward the other point and take
the cubic Taylor polynomial in units of $h$ on $[-1,2]$ as in
Lemma~\ref{lem:edge-roots}. Both sample values are $O(E)$, the remainder is $O(T^{r-4}h^4)$, and the polynomial being approximated is nonnegative on the enlarged interval. Thus \eqref{eq:cubic} after normalization gives cubic norm $O(E+T^{r-4}h^4)$.
Thus for $j=2,3$ the derivative ratios are
$O(h^{-j}+Q^2h^{4-j})=O((h^{-1}+Qh)^j)$.
Nonnegativity at $x\pm (h^{-1}+Qh)^{-1}$ and the fourth order
remainder give the same bound for $j=1$. Indeed with $U_0=h^{-1}+Qh$ we have $U_0^{-1}\le h$ and $U_0\ge2\sqrt Q$, so the quadratic, cubic and remainder terms at these two points are all $O(E)$.

Choose a large fixed $K_0$ and put
$\Lambda(x)=\max(L(x),K_0 m)$. Greedily choose a remaining
projection $x_i$ of largest $\Lambda_i=\Lambda(x_i)$, and remove
all projections at distance at most $K_1/\Lambda_i$ from it,
including repetitions. Here $K_1$ is a sufficiently large constant
relative to the constant in (R6), then $K_0$ is taken much larger
than $K_1$. We claim
\[
                    \sum_i\Lambda_i\le C T(m^2+Q).              \tag{R7}
\]
The representatives with $\Lambda_i\le 2K_0m$ have mutual gaps
at least $K_1/(2K_0m)$ and contribute $O(Tm^2)$ since $Tm\ge1$.
For the others, (R6) implies that every later representative is at
distance at least $c_3\Lambda_i/Q$. Indeed for gaps at most $T/8$
we have $h^{-1}<\Lambda_i/K_1$ by the deletion rule and $m<\Lambda_i/(2K_0)$. These terms can be absorbed in (R6) because $L(x_i)=\Lambda_i$ for these representatives. For larger gaps use $\Lambda_i\le C TQ$ by the first estimate in (R6), again absorbing $m$. Hence intervals of suitably small radii
$c_4\Lambda_i/Q$ around these larger representatives are disjoint
because the sequence is nonincreasing. They lie in an interval of
length $O(T)$, proving (R7).

\paragraph{Local zero counts for a representative.}
Fix a representative $x_i$ and abbreviate $\Lambda_i=\Lambda$.
On every disk of radius $R\le c_5/m$ centered there, with a small
fixed $c_5$, the two small-side polynomials satisfy
\[
 |P(z)|\le C E(1+R\Lambda)^4 .
\]
This is Taylor's formula through the third derivative and the
complex fourth derivative bound on the enlarged band. We choose
$c_5$ small enough that $z/x_i$ stays close to one. For both signs
the linear factors of $s_a$ and the quantities $\tau_a$ change by
arbitrarily small relative amounts on the disk. The polynomials
$V$ and $V+2^jU$ are nonzero there. Here $V,U$ are the denominators
and numerators of $\tau_a$ in (R4). The large-side $P$ stays close
to one by the first derivative bound on the strip. Thus the large-side
$W$ is nonvanishing there, and the associated rational $R_a^{\rm large}$
is analytic and bounded. We can divide it out in counting roots,
as follows.

For the small side write, using its own $J$,
\[
 B_a=(P/a+1/2)(1+J),\qquad
 A_a=(P/a)^2 J+\eta\tau B_a,\qquad
 C_a=a A_a+R_a^{\rm large} B_a.
\]
Then $G_a^{\rm small}=(1-a)aA_a/C_a$. In fact
$W_{\rm small}=aHV B_a$ and
$M_{\rm small}=a^2HV A_a$. Thus after removing nonvanishing
analytic factors, the two cleared increments have precisely the
zeros of
\[
 I=(1-d)A_d C_D-(1-D)(D/d)A_D C_d,\qquad
 (D/d-1)C_d C_D-I.
\]
To check multiplicities, let $L_a^*=aH V W_{\rm large}$ with $H,V$ from the small side. The original common denominator is $L_a^* C_a$, and the small numerator is $(1-a)a L_a^* A_a$. Thus the cleared increments are the displayed functions times exactly $dL_d^*L_D^*$, nonzero as a factor throughout this disk. These formulas do not require $C_a$ to be nonzero off the real axis. In particular no factor containing possible zeros of the small-side normalization has been cancelled.

At the center $C_a\ge1/6$ since $B_a\ge1/2$ and the normalizing
sum is at least $1/3$. Each displayed function has value at least
$\exp(-C H_0)$ by (R2), (R5) and
$\tau_d\ge\exp(-C H_0)$ for the small side. Indeed the two functions at the center are $C_d C_D/d$ times the two real increments. The large-side increment has the first bound in (R2) and the small one has that bound or (R5). The lower bound on $\tau_d$ follows from $s_d\asymp T$ and $d^b=(m^{-r/A})^B$. On the whole disk
both functions have modulus at most
\[
                 \exp\!\left(C(H_0+\log(1+R\Lambda))^2\right).  \tag{R8}
\]
Indeed $\log(1+|q|)\le C(H_0+\log(1+R\Lambda))$ there.
For $J$, the sum of the logarithms of the upper bounds
$1+C|q|^6/(1+2^j\tau(x_i))$ is bounded by a constant times the
square of $1+\log(1+|q|)+\log(1/\tau(x_i))$, splitting off the
geometric tail. Substitution yields (R8). This normalization removes
the powers of $1/d$ that would otherwise enter the disk bound.

Take the first disk of radius $4(K_1+1)/\Lambda$, and successively
double it, stopping at the largest such radius at most $c_5/m$ (hence greater than $c_5/(2m)$). Increase $K_0$ if necessary so the first
disk is allowed. Reduce $c_0$ so all assigned roots of height
$v<c_0/m$ lie in the half-radius disk at the final step. At step
$j\ge0$ Jensen's bound gives at most $C(H_0+j+1)^2$ roots inside
the half-radius disk. In the first one, assigned roots have
$v^{-1}\le C H_0\Lambda$ by the greedy order. Each newly covered
assigned root at step $j\ge1$ has $v^{-1}\le C2^{-j}\Lambda$,
since its horizontal displacement is at most $K_1/\Lambda$.
The number at each step counts both functions, including multiplicities. Indeed the half-radius disk at step $j-1$ has radius $2^j(K_1+1)/\Lambda$. A newly covered root has height at least $\sqrt{4^j(K_1+1)^2-K_1^2}/\Lambda$. The first disk contributes $O(T\Lambda H_0^3)$, and the subsequent disks together contribute at most
\[
 C T\Lambda\sum_{j\ge1}2^{-j}(H_0+j+1)^2\le C' T\Lambda H_0^2 .
\]
Only roots assigned to this representative enter its cost. Disks of distinct representatives may overlap without requiring any separation of their complex roots.

By (R7) the cost per group is at most
\[
 C H_0^3\big(m^2T^2+T^{r/2}/\sqrt E\big).
\]
The first term sums to $O(m^2)$ because $T\le2m^{-\gamma}$ and
there are $O((\log m)^2)$ groups. For the second term let
$t=T/m^{-r/A}$ and put $E=(T^A+d)2^j$ where $j$ ranges over
a unit-spaced sequence bounded below by a fixed constant. Then
\[
 \frac{T^{r/2}}{\sqrt E}
 = m^2\,\frac{t^{r/2}}{\sqrt{1+t^A}}\,2^{-j/2},
 \qquad H_0\le C(1+|\log t|+|j|).
\]
The equality uses $A=r^2/(r-4)$. For $t\le1$ the factor in $t$ is bounded by $t^{r/2}$, and for $t\ge1$ it is bounded by $t^{-(A-r)/2}$. Both exponents give geometric decay on the dyadic bands, uniformly even if the dividing scale falls between bands. The lower bound on $j$ is independent of the band, and $2^{-j/2}$ absorbs the cubic polynomial in $|j|$. This proves the $O(m^2)$ bound without replacing $H_0$ everywhere by its maximum. The constant cost per root is already covered by the degree $O(m\log m)$. This proves the critical mixture bound. For effectiveness, the lower endpoint estimates $\xi_{a,e}$ can be obtained by taking successive maxima with zero of certified rational lower bounds of precision $a/100$. Given the Lipschitz and margin data, $c_*$ and $c_1$ may be chosen conservatively by the real inequalities above. The real construction only needs these estimates, rational operations and the approximation certificates. As in Theorem~\ref{thm:rat-series},
the degree bound justifies a terminating rational multiplier search.
\end{proof}
\section{Series, compatibility and convex corrections}

\subsection{An effective polynomial series at arbitrary regularity}

For a continuous function $f:[0,1]\to[0,1]$, apart from the constants $0,1$, a necessary and sufficient condition for a probability mixture of rational-coefficient Bernstein experiments is
\[
 \min(f(x),1-f(x))\ge c\min(x,1-x)^a
 \quad (0<x<1),\qquad c>0,\quad a\in\mathbb N.             \tag{S1}
\]
Necessity follows by retaining one positive term for each outcome and bounding its probability below by a positive multiple of a monomial $x^k(1-x)^{n-k}$. The same argument works with rational-function components whose numerator and complementary numerator have nonnegative Bernstein coefficients and whose denominator is positive in the interior. The denominator has a finite upper bound.

\begin{proposition}
Given (S1), a modulus of continuity and certified evaluations of $f$, one can take weights $\frac14(3/4)^j$ for $j\ge0$ and component coefficients in $\{0,1\}$. No maximization of the target is needed.
\end{proposition}
\begin{proof}
Starting with $F=f$, choose rational $\eta\in(0,1/4)$ so that a displacement at most $\eta$ changes $F$ by at most $1/16$. At each type $k/n$ evaluate $F$ to within $1/16$ and assign a one exactly when the rational estimate is at least $1/2$. Call the resulting polynomial $P$. If $F(x)<3/8$, a one requires a displacement greater than $\eta$ up to irrelevant equalities. We claim that $P(x)\le2F(x)$ there for large enough $n$. For $x$ near zero the event requires at least $\eta n$ successes. Select $a$ of these successes by a union bound. Conditional on any such positions, the other independent trials must still deviate by at least $\eta/2$ in their fraction when $n\ge 2a/\eta$. The same argument near one uses failures. More precisely, to get the factor $x^a$ when $x\le1/2$ it suffices that either the discrepancy is upward or $x\ge\eta$ (in the second case no marking is needed). Thus
\[
 P(x)\le 2\left(n^a+\eta^{-a}\right)
       \exp(-(n-a)\eta^2/2)\min(x,1-x)^a .
\]
The analogous estimate holds for $1-P$ when $1-F<3/8$. For the residual induction one needs both $P/4<F$ and $(1-P)/4<1-F$ in the interior. When $F\ge3/8$ we have $P/4\le(2/3)F$, and in the other case choose $n$ so the displayed prefactor is at most $2c$, with $c$ the current constant in (S1). Use the same choice for the complement. All choices can be certified rationally, replacing $\exp(-z)$ by $(1+z/b)^{-b}$ for an integer $b>a$.

Now $F_{\rm new}=(F-P/4)/(3/4)$ is continuous in $[0,1]$, has range there and satisfies (S1) with $c$ replaced by $4c/9$. A modulus follows from the preceding one and $\|P'\|_\infty\le n$. Iterate. The residual weight after $J$ steps is $(3/4)^J$, which proves uniform convergence. Assign that weight to zero for a finite approximation. This is a rate by number of terms, with no claim on degrees.
\end{proof}

Without (S1), an approximate series always exists. Take a single Bernstein polynomial of sufficiently large degree and round the grid values within the desired allowance inside $[0,1]$. For a displacement tolerance $\eta$ giving oscillation at most $\epsilon/3$, the contribution from larger displacements is at most $1/(4n\eta^2)$ by variance. Choose this and the rounding error at most $\epsilon/3$. If the target has an interior zero and is positive elsewhere, every exact positive mixture would be impossible by (S1). The same holds for an interior one by complementation. For the degree rates with smoothness, use Sections 1--4. If one asks only for increasing Bernstein coefficients under elevation, one may allow signed initial coefficients. The signed extrapolants from Section 1 shifted down by the geometric error allowance work for every order, even without range assumptions. On the finitely many earlier levels start at a sufficiently negative constant so the first elevation is increasing. This last initialization does not represent a decision probability.

\subsection{The general implication (PB) fails even with linear operators}

Occil's problem page records earlier counterexamples for a constant target, including an alternating perturbation credited to Zachary L.~Perkinson. The example here uses a nonlinear target with nonzero highest derivative and a linear sequence of operators converging to the identity on every continuous input. In this notation (PB) asks for a lower bound $-C_1M n^{-r/2}$ on the degree-$2n$ coefficients of $B_{2n}W_{2n}f-B_nW_nf$ under the stipulated approximation hypothesis.

For every integer $r\ge1$, take $f(x)=1/4+x^d/4$, $d=\max(2,r)$. At $n\ge d$ take as baseline its exact degree-$n$ coefficients. These are obtained by a bounded linear procedure on continuous inputs, for instance by first interpolating at $d+1$ fixed distinct rational nodes. To make the operators converge to the identity on \emph{all} continuous inputs, add the raw grid samples of the input minus its interpolant. At $n=4^j\ge 2b$ add to the baseline polynomial
\[
 4 f(0)n^{-\sigma} x^b(1-x)^b(1-2x)^{n-2b},
 \qquad 0<\sigma<r/2,\quad b\in\mathbb N,\quad b+\sigma\ge r/2 .
\]
Extend each grid vector by linear interpolation to define $W_n$. Finitely many small degrees may use the raw grid. The perturbation before scaling has coefficients
\[
 (-1)^{k-b}\frac{\binom{n-2b}{k-b}}{\binom nk}
\]
with the convention of zero for invalid indices. Their absolute values are at most one and tend to $4^{-b}$ within bounded distance of the center. Its function norm is $O_b(n^{-b})$ by maximizing $z^b(1-4z)^{(n-2b)/2}$ over $0\le z=x(1-x)\le1/4$. The unperturbed interpolation procedure converges on all inputs since fixed polynomial coefficients tend uniformly to their grid values. Thus the hypothesis holds for the specified nonlinear $f$ with nonzero highest derivative, but a negative central discrepancy of order $n^{-\sigma}$ occurs in the transition from $n/2$ to $n$. One may take $\sigma$ rational and evaluate the scalar to comparable rational precision. For $r>2$ a convergence assumption $\|W_n f-f\|=o(1/n)$ together with $\|B_nW_nf-f\|=o(1/n)$ forces $f$ affine if $f$ is $C^2$, by the classical Voronovskaya limit $n(B_nf-f)\to x(1-x)f''/2$. Thus imposing arbitrarily fast raw coefficient convergence need not be meaningful for nonlinear targets.

\subsection{An exact answer for the two convex prescriptions}

For continuous convex $f$, either proposed correction can be nested along an entire infinite dyadic chain only when $f$ is affine. For the midpoint version assume symmetry as in the question, so this leaves only constants. Indeed a nonaffine convex function has $B_nf(x)>f(x)$ at every interior point by strictness of Jensen's inequality for a law with full grid support (equality would force affinity between the endpoint support points). The maximum error is positive and attained in the interior. After subtracting it, the lower polynomial touches $f$ there. The midpoint correction touches at the midpoint by definition. If the sequence were nested, every later increment would vanish at that interior contact because the sequence converges to $f$. A Bernstein polynomial with nonnegative coefficients vanishing there is identically zero. The sequence would be stationary from then on, impossible since the corrected polynomial differs from $f$ at both endpoints. The affine converse is immediate.

More generally the smallest scalar shift making $B_nf-c_n$ nested along a dyadic chain with $c_n\to0$ is
\[
 c_n=\sum_{j\ge0}\max_k\left\{[B_{2^j n}f]_{2^{j+1}n,k}-
                     f(k/(2^{j+1}n))\right\}
\]
whenever finite. The coefficient tests force each consecutive shift difference to dominate its displayed summand, and equality suffices. Convexity makes the summands nonnegative. The sum converges for Lipschitz targets by the hypergeometric variance bound. This gives a direct replacement for both shifts, with a separate coefficient range check when a factory is required. The original page credits J.~Taylor and H.~Ma and W.~Zhang for the failure of the prescriptions.
\appendix
\section{Explicit constants for the Lorentz construction}

We give conservative constants for O.~Holtz, F.~Nazarov and Y.~Peres,
\emph{New coins from old, smoothly}, arXiv:0808.1936v3 (HNP),
Lemmas 15, 17--22, 24 and 25 and the iteration in Section 5.
Here $\alpha=r+\rho$ with $r\ge0$ integral and $0<\rho<1$.
Write $H(f)=[f^{(r)}]_\rho$ for their seminorm,
$v(x)=x(1-x)$, $\Delta=\Delta_n(x)=\max(1/n,\sqrt{v(x)/n})$,
and $p_{nk}(x)=\binom nk x^k(1-x)^{n-k}$. We use
\[
 \max\left(\frac{\Delta_n(y)}{\Delta_n(x)},
           \frac{\Delta_n(x)}{\Delta_n(y)}\right)
 \le 1+|y-x|/\Delta_n(x).
\]
Indeed $|\Delta_n(y)^2-\Delta_n(x)^2|\le |y-x|/n$ and both scales
are at least $1/n$. Let $B_j^*$ be the $j$th Bell number, $B_0^*=1$.

\paragraph{Lemmas 15 and 18, and Corollary 16.}
For $K\sim\operatorname{Bin}(n,x)$ write $T_j=\mathbb E(K-nx)^j$,
$\tau_0=1$, $\tau_1=0$, $\tau_j=-\sum_{i=2}^j T_i\tau_{j-i}/i!$.
Then the Lorentz operator is
$Q_n g=\sum_{i=0}^r n^{-i}\tau_i B_n(g^{(i)})$.
It reproduces polynomials through degree $r$, by inserting their
finite Taylor expansions in this formula and using the recurrence.
Set
\[
 E_j=B_j^*\max(1,j)^j,\quad A_0=1,\quad A_1=0,\quad
 A_j=\sum_{i=2}^j E_i A_{j-i}/i!\quad(j\ge2).
\]
For $S_j=T_j$ or $\tau_j$ use $C_j=E_j$ or $A_j$, respectively.
In its degree-$j$ homogeneous expansion in $x,1-x$, the coefficient of
$x^i(1-x)^{j-i}$ has absolute value at most
$C_j n^{\min(i,j-i)}$. Also
\[
 |S_j^{(\ell)}(x)|\le C_j\max(1,j)^\ell n^j\Delta^{j-\ell}.
\]
To see this, expand the centered sum by index partitions. Singletons
vanish. Each block of size $d\ge2$ contributes
$x(1-x)\sum_{q=0}^{d-2}(-x)^q(1-x)^{d-2-q}$.
For $m$ blocks there is a factor $(n)_m$ and at least $m$ copies
of both $x$ and $1-x$. The sum of absolute scalar coefficients
before the factors $(n)_m$ is at most $E_j$.
Multiplication preserves this description with block counts added,
giving the bound $A_j$. After $\ell\le j$ derivatives each term costs
at most $\max(1,j)^\ell n^m v(x)^{\max(m-\ell,0)}$ apart from its
scalar. For $\ell\le m$, use $v\le n\Delta^2$, $2m\le j$ and
$n\Delta\ge1$. For $\ell>m$ use $n^m\le n^\ell$. This proves both
claims, with higher derivatives zero.

\paragraph{Lemma 17.}
For $t\ge0$ put $J(t)=B^*_{2\lceil t\rceil}$ and define
\[
 R(t,\ell)=\ell! J(t)+
 2^{\ell+\lceil t\rceil}\bigl(J(t)+\max(1,\ell)^{\lceil t\rceil}\bigr).
\]
Then $\sum_k|k/n-x|^t |p_{nk}^{(\ell)}(x)|\le R(t,\ell)\Delta^{t-\ell}$.
Indeed, for any binomial $W$ of size $m\le n$ with bias $x$,
$\mathbb E|W-mx|^{2t}\le J(t)(n\Delta)^{2t}$.
For integer $t$ this follows by index partitions since each block
costs at most $v$ in absolute expectation and $nv\le(n\Delta)^2$.
Moment interpolation gives the other cases.
If $nv\ge1$, the ratio $p_{nK}^{(\ell)}/p_{nK}$ is $\ell!$ times
the sum over $\ell$-subsets of the products of $(X_i-x)/v$ for the
individual Bernoulli draws $X_i$. This follows by differentiating the
word probability, and the sum is symmetric. Distinct subsets are
orthogonal by centering. Its squared norm including the factorial is
$(\ell!)^2\binom n\ell v^{-\ell}$. Cauchy--Schwarz gives the first
term in $R$. If $nv<1$ and $\ell\le n$, the derivative is
$(n)_\ell\sum_{a=0}^\ell(-1)^{\ell-a}\binom\ell a p_{n-\ell,k-a}$,
with invalid indices zero. Now $|W+a-nx|\le |W-(n-\ell)x|+\ell$
and $n\Delta=1$, giving the second term. For $\ell>n$ there is
nothing to bound.

\paragraph{Lemmas 19--22.}
Use the finite sums
\[
 S_d(t)=\sum_{i=0}^r\sum_{\ell=0}^d\binom d\ell A_i
          \max(1,i)^\ell R(t-i,d-\ell),\qquad t\ge r.
\]
Admissible constants are
\[
 \begin{split}
 C_{19}&=\max_{0\le d\le r} S_d(\alpha),\qquad C_{20}=S_{r+1}(\alpha),\\
 C_{21}&=\max(1+2C_{19},2C_{20}),\qquad
 C_{22}=S_{r+1}(r+1)+S_{r+1}(r+2).
 \end{split}
\]
Subtract the fixed Taylor polynomial of order $r$ at $x$. Its remainder
in derivative $i$ is bounded at $y$ by $H(f)|y-x|^{\alpha-i}$.
Leibniz's rule and the two derivative bounds above give
$|(f-Q_n f)^{(d)}(x)|\le C_{19}H(f)\Delta^{\alpha-d}$ for $d\le r$
and $|(Q_n f)^{(r+1)}(x)|\le C_{20}H(f)\Delta^{\rho-1}$.
For the seminorm of $Q_n f$, put the larger scale at $x$.
If $|y-x|\ge\Delta$, compare both $r$th derivatives to those of $f$.
Otherwise use the mean value theorem and the scale ratio bound.
This gives $H(Q_n f)\le C_{21}H(f)$.
Finally if $|f^{(r+1)}|\le\Delta_n^{-\beta}$, $0\le\beta\le1$,
the Taylor remainder in derivative $i$ is bounded by
$\Delta^{-\beta}|y-x|^{r+1-i}(1+|y-x|/\Delta)$.
The same two sums give $|(Q_n f)^{(r+1)}|\le C_{22}\Delta_n^{-\beta}$.

\paragraph{Lemma 24 with absolute values.}
If $|g^{(j)}(y)|\le\Delta_n(y)^{\alpha-j}$ for $0\le j\le r$,
then the absolute degree-$(n+r)$ coefficients of $Q_n g$ are bounded
by the corresponding coefficients of $C_{24} B_n(\Delta_n^\alpha)$,
where
\[
 C_{24}=\sum_{j=0}^r A_j(j+1)(4j+3)^{j/2}(1+j)^{\alpha/2}.
\]
For the $j$th term take degree $n+j$ and type $u\le(n+j)/2$,
the other half following by reflection. The weight of $t$ marks
on the last $j$ places is at most $\binom jt (u/(n+j))^t$ by
a union bound. Write $s=u-t$ and $d_s=n\Delta_n(s/n)$.
After using the bound on $\tau_j$ and dividing its homogeneous
coefficient by $\binom jt$, the absolute contribution is at most
\[
 A_j\Delta_n(s/n)^\alpha d_s^{-j}
      n^{\min(t,j-t)}(u/(n+j))^t .
\]
The last two factors after $d_s^{-j}$ are at most $\max(1,u^{j/2})$
by reducing the exponent $t$ of the fraction to $\min(t,j-t)$.
Also $u\le(4j+3)d_s^2$, since $s\le2n/3$ if $n\ge3j$, and $u\le2j$
otherwise. The squared scales at admissible $s$ differ by at most
$j/n^2$, so their $\alpha$ powers are at most $(1+j)^{\alpha/2}$
times their hypergeometric average. Sum over $t$, then elevate to
$n+r$ and sum over $j$.

The absolute values in the hypothesis matter. With only upper bounds
as in the displayed statement of HNP v3, take $r=n=2$ and a smooth
nonpositive bump $g''$ of depth $M$ centered at $1/2$ with support of
width $M^{-2}$, and $g(0)=g'(0)=0$. All three functions are
nonpositive and $\|g\|_\infty\le 1/M$, but
$Q_2g(1/2)=B_2g(1/2)+M/32$. The iterative application supplies the
needed two-sided bounds.

\paragraph{Lemma 25 and the width parameter.}
Put $a=\alpha/2$, $\gamma=2^{a/2}-1$, $q=(1+\gamma)2^{-a}$,
$M=(\max(1,a)/(1-q))^2$ and
\[
 \theta_\alpha=1+\frac{qM^a}{1-(1+\gamma)2^{-\alpha}},
 \qquad \phi_n(x)=\theta_\alpha n^{-\alpha}+(v(x)/n)^a .
\]
Then $\Delta_n^\alpha\le\phi_n\le(1+\theta_\alpha)\Delta_n^\alpha$.
The scale ratio bound and Lemma 17 imply
$B_n\phi_n\le C_{25}\Delta_n^\alpha$ with
$C_{25}=(1+\theta_\alpha)2^\alpha(1+R(\alpha,0))$.
Moreover $B_n\phi_n$ elevated to degree $2n$ dominates
$(1+\gamma)B_{2n}\phi_{2n}$. Indeed, write $x=k/(2n)$ and let $Y$
be the fraction of marks in $n$ draws without replacement.
Since $\mathbb E|Y-x|\le\sqrt{v(x)/n}$ and $v$ is 1-Lipschitz,
\[
 \mathbb E v(Y)^a\ge v(x)^a
 \left(1-\frac{\max(1,a)}{\sqrt{nv(x)}}\right)
 \quad(v(x)>0).
\]
Here $(1-z)_+^a\ge1-\max(1,a)z$ for $z\ge0$.
For $nv(x)\ge M$ this supplies the desired factor $q$ on $v(x)^a$.
Otherwise the slack in the constant term pays the whole deficit.

\paragraph{The stride and the envelope multiplier.}
Put $\beta=1-\rho$, $A=\max(1,(4C_{19})^{1/\rho})$.
Choose the least integer $s\ge1$ such that $b=2^s$ satisfies
\[
 2(1+C_{22})b^{-\beta/2}
 \max\{1,C_{20}[2A(1+A)]^\beta/C_{21}\}\le1.
\]
On levels $n=n_0 b^j$ let $F_n=F_{n/b}+Q_n(f-F_{n/b})$, with
$F_{n_0/b}=0$. Then
\[
 |F_n^{(r+1)}|\le2C_{20}H(f)\Delta_n^{-\beta},
 \qquad H(F_n)\le2C_{21}H(f).
\]
For induction, write $F_n=Q_n f+\Psi$ with
$\Psi=(I-Q_n)F_{n/b}$. Since $\Delta_{n/b}\ge\sqrt b\,\Delta_n$,
Lemma 22 gives
$|\Psi^{(r+1)}|\le2(1+C_{22})C_{20}H(f)b^{-\beta/2}\Delta_n^{-\beta}$,
which proves the derivative bound. To bound $H(\Psi)$ again place
the larger scale at $x$. For $|x-y|\ge A\Delta$, Lemma 19 gives
a H\"older quotient at most $4C_{19}C_{21}H(f)A^{-\rho}$.
For smaller separations the derivative bound for $\Psi$ gives at most
$2(1+C_{22})C_{20}H(f)b^{-\beta/2}[2A(1+A)]^\beta$.
Thus $H(\Psi)\le C_{21}H(f)$ as required.

Lemma 19 now gives $|(f-F_n)^{(j)}|\le C_{19}(1+2C_{21})H(f)
\Delta_n^{\alpha-j}$ for $j\le r$. Set
\[
 W=C_{24}C_{19}(1+2C_{21})H(f)b^\alpha,\qquad
 D=1+W/\gamma .
\]
Use $\Delta_{n/b}\le b\Delta_n$ here. The ratio is exactly $b$ at
the endpoints, so the smaller factor $b^{\alpha/2}$ in Step 4
of HNP v3 is insufficient for this comparison.
Lemma 24 bounds the absolute coefficients of each increment after
the first by those of $W B_n\phi_n$ at degree $n+r$.
Repeated width domination therefore nests the envelopes
$F_n\pm D B_n\phi_n$ coefficientwise at the stated levels.

For $\eta\le f\le1-\eta$, $\eta>0$, take $n_0\ge r$ a power of two large
enough that
\[
 n_0^{-1}\sum_{j=2}^r A_j\|f^{(j)}\|_\infty
 +n_0^{-a}\left(\frac{W}{b^a-1}+D(1+\theta_\alpha)\right)
 \le\eta .
\]
Indeed, the first term bounds the coefficient correction to $B_{n_0}f$
by Corollary 16. The increments are bounded by $W n^{-a}$ using
Lemma 24 with $B_n(\Delta_n^\alpha)$, and the final envelope correction
is bounded by $D(1+\theta_\alpha)n^{-a}$. This proves validity of
every level. The gap is at most $2D C_{25}\Delta_n^\alpha$.
One can elevate each level to the next power of two and repeat it
until the next active degree, using trivial bounds initially.
\clearpage
\phantomsection
\section*{Sources and conventions}
\addcontentsline{toc}{section}{Sources and conventions}
We take the problem list and operator names from P.~Occil, \href{https://peteroupc.github.io/bernreq.html}{\emph{Open Questions on the Bernoulli Factory Problem}}, \href{https://peteroupc.github.io/bernapprox.html}{\emph{Approximations in Bernstein Form}} and \href{https://peteroupc.github.io/bernsupp.html}{\emph{Supplemental Notes for Bernoulli Factory Algorithms}}. The mathematical existence results here use decision trees, without assuming a finite program for arbitrary real target data. Algorithms using certified evaluations assume a known modulus or the indicated smoothness and margin data. Transcendental functions used for analysis in the approximation proofs are unnecessary in the rational search algorithms. Constants, notation and smoothness indices are local to sections.

\begin{enumerate}
\item O.~Holtz, F.~Nazarov and Y.~Peres, \href{https://arxiv.org/pdf/0808.1936v3}{New coins from old, smoothly}, Constr.\ Approx.\ 33 (2011), 331--363. Appendix A refers specifically to the numbering and displays in arXiv v3.
\item W.~Hoeffding, \href{https://doi.org/10.1080/01621459.1963.10500830}{Probability inequalities for sums of bounded random variables}, JASA 58 (1963), 13--30, especially Section 6.
\item \c S.~Nacu and Y.~Peres, \href{https://arxiv.org/abs/math/0309222}{Fast simulation of new coins from old}, Ann.\ Appl.\ Probab.\ 15 (2005), 93--115. See the use of Bernstein coefficients for embedding decisions.
\item H.~Ma and W.~Zhang, \href{https://doi.org/10.5281/zenodo.24663756}{Sharp corrections for Occil's Bernstein question: beyond Taylor's counterexample}, as cited by Occil.
\end{enumerate}
\paragraph{Disclosure.} OpenAI ChatGPT and Codex assisted with mathematical development, writing and review. The text is primarily AI-generated. Human understanding covers the statements and results. Independent review of the proofs is pending.
\end{document}